\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,graphicx}
\usepackage[letterpaper,left=.95in,right=.95in,top=.83in,bottom=.88in]{geometry}
\usepackage{fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{24485A}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,
 pdftitle={Which rational toric domains have an infinite symplectic staircase?},
 pdfauthor={Research project prompted by Jonathan Noel},bookmarksnumbered=true}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{sourceconj}{Conjecture}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\meas}{\operatorname{meas}}\newcommand{\PD}{\operatorname{PD}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Which rational toric domains have\\[3pt] an infinite symplectic staircase?}\par\vspace{7pt}
{\large Rational accumulation and signed sums of fractional parts}\par\vspace{6pt}
{\small Proofs and People research draft \quad$\cdot$\quad 1 December 2026}
\end{center}
\begin{abstract}
Cristofaro-Gardiner, Holm, Mandini and Pires constructed infinite staircases for twelve rational moment polygons. We give a proof that their list is complete. The first step rules out rational accumulation, including for finite-type targets with real weights. It uses the last square in the Euclidean tiling of a rational rectangle. The second step treats irrational accumulation by summing the ellipsoid lattice counts over all residues of the target perimeter. The obstruction is a sum of two quadratic rotation discrepancies. We prove that its positive and negative extrema each grow as a constant times $\log N$, with bounded error. These results resolve Conjectures 1.23 and 6.16 of the four authors. We also determine which polydisks meet volume at a rational candidate, compute the embedding function of positive-genus ruled surfaces and their blowups, and examine how triangle discrepancy changes with the scale.
\end{abstract}

\section{The problem and the results}
The four-dimensional ellipsoid $E(u,v)$ is the set
$\pi |z_1|^2/u+\pi |z_2|^2/v<1$ in $\mathbb C^2$ with its standard symplectic form. For a target $X$, let $c_X(a)$ be the infimum of the action dilations $\lambda$ for which $E(1,a)$ embeds symplectically in $\lambda X$, where $a\ge1$. For a closed target, dilation means multiplying its symplectic form by $\lambda$. An \emph{infinite staircase} means that $c_X$ has infinitely many nonsmooth points \cite[Definition~1.2]{cg}.

The moment map $(z_1,z_2)\mapsto(\pi|z_1|^2,\pi|z_2|^2)$ sends an ellipsoid to a triangle and a polydisk $P(A,B)$ to a rectangle with sides $A,B$. For a convex toric domain the moment region is a convex set in the first quadrant. A rational domain has a finite negative weight expansion with rational weights \cite[Definition~1.9]{cg}. Throughout the classification we allow an overall scaling. A \emph{reflexive polygon} in dimension two is a lattice polygon with a unique interior lattice point, translated to place that point at the origin.

\begin{sourceconj}[Cristofaro-Gardiner, Holm, Mandini and Pires, {\cite[Conjecture~1.23]{cg}}]
If $c_X$ has an infinite staircase for a rational convex toric domain $X$, then some positive dilation of its moment polygon is reflexive, up to integral affine equivalence.
\end{sourceconj}

\begin{theorem}[The classification]\label{thm:classification}
The rational convex toric domains with infinite staircases have precisely the twelve moment polygons in \cite[Figure~1.10]{cg}, up to scaling and integral affine equivalence. The twelve polygons have six negative weight expansions, represented by
\[
 (3),\quad (3;1),\quad (3;1,1),\quad (3;1,1,1),\quad
 (3;1,1,1,1),\quad (4;2,2).
\]
For a closed rational symplectic four-manifold whose symplectic class is proportional to a rational class, the complete list up to scaling and symplectic equivalence consists of the monotone projective plane with zero through four blowups and the equal-area product $S^2\times S^2$.
\end{theorem}
The constructions for all twelve polygons and all six lists are due to Cristofaro-Gardiner, Holm, Mandini and Pires \cite[Theorems~1.4 and~1.19, Lemma~3.3]{cg}. The assertion proved here is exhaustiveness. For a closed manifold, rationality refers to its diffeomorphism type. The hypothesis on the cohomology class of the form is separate.

\subsection*{Where could a staircase accumulate?}
For a target with negative weights $(b;b_1,\ldots,b_N)$, put $P=3b-\sum b_i$ and $V=b^2-\sum b_i^2$. The volume bound is $v(a)=\sqrt{a/V}$. The accumulation theorem \cite[Theorem~1.13]{cg} singles out a candidate $a_0\ge1$ by
\begin{equation}\label{eq:acc-intro}
                 1+a_0=P\,v(a_0).
\end{equation}
An infinite staircase can only accumulate there, and it requires $c_X(a_0)=v(a_0)$. We call this equality \emph{volume contact}, or a \emph{full filling} in the infimum sense.

\begin{theorem}[Exclusion of rational accumulation]\label{thm:rational}
For every finite-type convex toric domain and every closed rational symplectic four-manifold, a staircase has irrational accumulation point. The weights may be real. If a rational candidate meets volume, the target weights are proportional to integers.
\end{theorem}
At a nonintegral rational candidate meeting volume, the graph has one affine segment immediately to the left and one to the right. The left slope is strictly less than $v'(a_0)$ and the right slope is strictly greater. At an integer candidate meeting volume, the graph follows the volume tangent on a right neighborhood, and that tangent bounds the graph above on the entire right ray. Within the rational-weight classes of Theorem~\ref{thm:classification}, volume contact at an \emph{irrational} candidate is sufficient for a staircase.

\subsection*{The number-theoretic conjecture}
For irrational $x$, define $C_x(0)=0$ and $C_x(n)=\sum_{k=1}^n(\{kx\}-1/2)$. This omits the constant term at $k=0$ in the display preceding \cite[(6.15)]{cg}. It is the normalization used by Duke \cite{duke} and makes the integral-trace cancellation exact.
\begin{sourceconj}[Cristofaro-Gardiner, Holm, Mandini and Pires, {\cite[Conjecture~6.16]{cg}}]
Let $a>0$ be quadratic irrational with $a+a^{-1}\in\Q$. The sum $C_a(n)+C_{1/a}(n)$ vanishes identically when $a+a^{-1}$ is integral. Otherwise it is $O(\log(2+n))$ and takes values at least $c\log n$ and at most $-c\log n$ along two infinite sequences, for some $c>0$.
\end{sourceconj}

\begin{theorem}[Signed extrema]\label{thm:arithmetic}
Let $x,y$ be two real quadratic conjugates and put $S(n)=C_x(n)+C_y(n)$. If $x+y\in\Z$, then $S(n)=0$ for every $n$. Otherwise for each sign there is a constant $\kappa_\pm>0$ such that
\[
             \max_{0\le n\le N}\bigl(\pm S(n)\bigr)
                     =\kappa_\pm\log N+O(1).
\]
Restriction to any fixed arithmetic progression of positive step preserves the corresponding coefficient.
\end{theorem}
Duke proved the absolute unboundedness for arbitrary irrational arguments of nonintegral rational sum \cite[Theorem~1]{duke}. He asked about one-sided boundedness. The sign matters here because an embedding gives a \emph{lower} bound on the triangle error. Absolute unboundedness alone is consistent with that bound.

\section{How the problem arose}
McDuff and Schlenk computed how large a ball must be to contain $E(1,a)$ \cite{ms}. Besides the lower bound $\sqrt a$ from volume, they found an infinite sequence of linear obstructions. The active obstruction changes at ratios of odd-index Fibonacci numbers. The corners converge to $\varphi^4$, where $\varphi=(1+\sqrt5)/2$. Figure~\ref{fig:fib} shows the curve from their theorem. Its increasing segments come from obstructions proportional to $a$ and its horizontal segments from obstructions constant in $a$.

\begin{figure}[htbp]\centering
\includegraphics[width=.95\linewidth]{figures/fibonacci.pdf}
\caption{The Fibonacci staircase for the unit ball \cite{ms}. The right panel enlarges the last part of the interval. With $g_0=g_1=1$ and $g_{j+2}=3g_{j+1}-g_j$, the graph meets volume at $a=(g_{j+1}/g_j)^2$ and turns horizontal at $a=g_{j+2}/g_j$. The vertical dotted line marks the accumulation point.}\label{fig:fib}
\end{figure}

Frenkel and M\"uller found the Pell staircase for the square polydisk \cite{fm}. Usher then constructed staircases for polydisks of irrational aspect ratio \cite{usher}. For rational ellipsoid targets, Cristofaro-Gardiner proved that the complete list of target eccentricities is $1,3/2,2$ \cite{special}. Almost toric mutations explain many of the known volume-filling embeddings, as shown by Casals and Vianna \cite{cv}. The accumulation theorem and twelve polygon constructions of Cristofaro-Gardiner, Holm, Mandini and Pires apply even to staircases whose successive inner corners lie above volume \cite[Remark~1.8, Theorems~1.13 and~1.19]{cg}.

For the one-point blowups of $\mathbb{CP}^2$, Magill, Pires and Weiler proved the conjectured classification and the irrationality of staircase accumulation. They proposed extending their criterion to finite toric blowups \cite[Theorems~1.1.1--1.1.2 and Remark~1.2.2]{mpw}. Magill subsequently related full fillings to triangular limits of almost toric diagrams \cite{magill}. McDuff and Siegel described the curves responsible for the known rigid del Pezzo staircases and observed that the known nonmonotone examples have forms without a rational multiple \cite[Remark~1.3.6]{siegel}.

\subsection*{The two missing steps}
The starting point for our proof is Section~6 of the four-author paper \cite{cg}. Its Assumption~6.5 sets aside rational accumulation. For irrational accumulation, the authors compare ECH capacities with the lattice count of a right triangle, following Hardy and Littlewood on lattice error \cite{hl} and Cristofaro-Gardiner, Li and Stanley on quasipolynomial Ehrhart counts \cite{cgls}. Their argument identifies the divisibility $P/V\in\Z$ as the condition that makes Pick's theorem yield a reflexive polygon. Wormleighton's capacity asymptotic supplies the needed bound on the target count \cite[Theorem~8]{worm}. The last step from divisibility to reflexivity is already in \cite[\S6]{cg}.

\emph{Rational candidate.} Suppose $a_0=p/q$ in lowest terms. Volume equality gives a finite packing vector of square zero. Cremona reduction carries it to the fiber $H-E_1$. On either side of a noninteger, the last Euclidean division defining the source weights gives an integral class $A$. Its intersection with the last exceptional divisor is visibly one in the original basis. If there is no obstruction rising linearly above volume, the same intersection in the fiber basis must be two. At an integer the Euclidean argument works only on the left. On the right, pairing lattice rows gives the tangent line itself. Earlier uses of ECH to identify a tangent segment near a particular rational center include \cite[\S2.5]{special} and \cite[Remark~5.21]{cg}.

\emph{Irrational candidate.} The four authors credit Peter Sarnak with suggesting a continued-fraction approach to their Conjecture~6.16 and a second approach using work of Hecke \cite[end of \S6]{cg}. The argument in \cite[(6.15)]{cg} evaluates the triangle count at multiples of $P$. When the eccentricity has integral trace, those samples can have constant error even for a target that fails the divisibility test. We sum over \emph{all} residues modulo $P$. The resulting rotation angles are the reciprocals of the two ellipsoid axes; their sum is exactly $P/V$. The positive excursions in Theorem~\ref{thm:arithmetic} therefore contradict volume contact unless $V$ divides $P$. This part of the classification needs only unbounded excursions, so the reader can defer the proof of their precise logarithmic rate.

\paragraph{Related questions.}
Appendix~\ref{sec:polydisks} determines exactly which polydisks attain volume at a rational candidate. Appendix~\ref{sec:ruled} proves the absence of staircases suggested in \cite[\S1.3]{cg} for blowups of sphere bundles over positive-genus surfaces. Together with the classification of closed uniruled symplectic four-manifolds recalled there, this extends the six-form list of Theorem~\ref{thm:classification} to all closed uniruled targets with symplectic class rational up to scale. Appendices~\ref{sec:scales} and~\ref{sec:metric} treat the distinct integer-dilation question of \cite[Conjecture~6.14]{cg}, both in its geometric normalization and at arbitrary scales.

\section{From embeddings to a cone of packing vectors}
A ball $B(r)=E(r,r)$ has moment triangle of side $r$. The negative weights of a toric target record the balls to add to a source packing inside a larger ball. The positive weights of a rational ellipsoid come from tiling its rectangle by squares. McDuff established the passage from ellipsoid embeddings to ball packings \cite{mcduff}; the two kinds of weights enter the same packing problem in \cite[(2.18)]{cg}. Embedding obstructions can therefore be compared by integral intersection products.
Write $w=(b;b_1,\ldots,b_N)$ for target data, with $b>0$ and $b_i>0$ after omitting zeros. For a convex toric domain this is its finite negative weight expansion. For a blowup of the projective plane the entries are the line area and the blowup sizes in a standard blowup presentation. The product with sphere areas $A,B$ uses $(A+B;A,B)$ in the ball-packing problem. The Lorentz pairing and anticanonical functional are
\[
 \langle(d;m),(e;n)\rangle=de-m\cdot n,\quad K(d;m)=3d-\sum m_i,
 \quad V=\langle w,w\rangle,\quad P=K(w).
\]
Here $V>0$ is the normalized volume, and $v(a)=\sqrt{a/V}$.

For rational arguments, the Euclidean weight expansion $W(x,y)$ is obtained from a rectangle of sides $x,y$ by removing successive squares of side $\min(x,y)$. Its squared norm is $xy$. For coprime $p,q$ its entries $W(q,p)$ are integers, the last is $1$, and the sum is $p+q-1$. Use zeros after an expansion terminates. The packing criterion at an infimum is membership of
\[
 Z(\lambda,a)=(\lambda b;\lambda b_i,W(1,a))
\]
in the closed ball-packing cone. Equivalently one packs the ellipsoid weights together with the target balls of sizes $\lambda b_i$ into $B(\lambda b)$. For toric targets see \cite[(2.18)]{cg}. For closed rational targets use the weight and blowup equivalence \cite[Theorem 4 and Section 3]{bho}, \cite[proof of Theorem 1.4 and Section 1.3]{cg}. In the latter description one may first remove the old exceptional balls, or embed the combined ball collection and blow up its old balls. The uniqueness of the marked blowup form gives the same embedding infimum. Statements at the infimum use weak inequalities and limits of strict packings.

The coordinate vector for an exceptional divisor $E_i$ has degree zero and multiplicity $-1$ there. A standard Cremona move adds $d-m_i-m_j-m_k$ to the degree and each of those three coordinates. It preserves the pairing, $K$, the closed cone and its exceptional class tests. Zero padding is permitted. Positive-degree exceptional classes have nonnegative integer multiplicities, square $-1$ and $K=1$. The classes $H-E_i-E_j$ give the line inequalities. We use the standard cone and reduction facts in \cite[Section~2.3]{usher} and \cite[Section~2.3]{cg}.

By the accumulation theorem \cite[Theorem 1.13 and Section 1.3]{cg}, if a staircase exists it has a unique accumulation point $a_0\ge1$, and
\[
  1+a_0=P\sqrt{a_0/V},\qquad c_X(a_0)=\sqrt{a_0/V}.
\]
For closed blowups keep the signed equality: the unbounded-degree sequence in the proof forces $a+1-v(a)P\to0$ before squaring (see \cite[(4.7)--(4.8)]{cg}). Thus $P>0$ for a staircase. We call a solution of this positive-perimeter equation a candidate, and equality in the volume bound there a full filling. These terms refer to the embedding infimum.

\section{A rational full filling forces a fiber}
A vector of square zero is called null. Karshon and Kessler give the standard reduction algorithm on the forward positive cone \cite[\S2]{kk}. Here the vector is on its boundary, and its entries can be irrational. The positive anticanonical evaluation supplies termination in this case.
\begin{lemma}\label{lem:reduction}
A finite nonzero real null vector in the closed packing cone with positive $K$ can be carried by finitely many standard Cremona moves and permutations to $(h;h,0,\ldots,0)$, where $h=K/2$.
\end{lemma}
\begin{proof}
Sort the multiplicities and pad with zeros if necessary. If the degree is smaller than the sum of the three largest entries, reflect in them. All entries stay nonnegative by cone membership. At a reduced nonnegative vector of degree $b$ with top entries $A\ge B\ge C$, square $V'$ and $P'=K$, one has
\[
 V'\ge b^2-A^2-B^2-C(3b-P'-A-B)\ge CP'+2(AB-C^2).
\]
The last inequality follows by substituting $b=A+B+C$ and using monotonicity in $b$ on the reduced range. If $V'=0$ and $P'>0$, this forces $C=0$. Then $b\ge A+B$ and nullity give $B=0$ and $b=A=P'/2$.

To establish termination for real entries, suppose the process continued indefinitely. The positive degrees would decrease to a limit, so their successive decrements would tend to zero. The bounded sorted vectors have compact closure. Every subsequential limit is nonnegative and reduced, since the negative defects tend to zero, and has the same square and $K$. By the preceding paragraph the only possible sorted limit is $(h;h,0,\ldots)$. Thus the entire sorted sequence tends to it. Eventually the largest multiplicity is separated from all others by more than $h/2$, and each decrement is less than $h/4$. It remains largest through the next move. Every such move leaves degree minus largest unchanged. This difference tends to zero and therefore is already zero. Nullity forces all other entries to vanish, ending the reduction. This is a contradiction.
\end{proof}

At a rational candidate $a_0=p/q$ in lowest terms let $v_0=v(a_0)$. At full filling $F=Z(v_0,a_0)$ is a finite null vector in the closed cone with
\[
 K(F)=v_0P-(p+q-1)/q=1/q.
\]
Lemma~\ref{lem:reduction} and its integral inverse show that $2qF$ is an integral primitive vector. Rescale the target entries by $2qv_0$. In this normalization all target entries are integral, $P=2(p+q)$, $V=4pq$, and $v_0=1/(2q)$. The target entries are primitive: a common odd prime would divide $p+q$ and $pq$, and a common factor two would make $2qF$ even, since its source entries are $2W(q,p)$. This proves the proportional rationality assertion of Theorem~\ref{thm:rational}.

\subsection*{Why a fixed transverse obstruction excludes accumulation}
Suppose on a punctured side of a rational full filling one has $c_X(a)\ge v(a)+\eta |a-a_0|$, $\eta>0$. For a positive-degree class of positive denominator, $E=(d;\tilde m,m)$, its obstruction is
\[
 \mu_E(a)=\frac{m\cdot W(1,a)}{D_E},\qquad D_E=db-\tilde m\cdot (b_i).
\]
An inequality with zero denominator is a background constraint whenever the source coordinates contribute nothing. At a point where the source contributes positively, feasibility for sufficiently large target dilations forces the denominator to be positive. For large $d$, $D_E$ is comparable to $d$, since $b>\|(b_i)\|_2$. Uniformly near $a_0$, $\mu_E(a)\le v(a)+O(d^{-2})$ by \cite[inequality (2.29)]{cg}; its proof is the Lorentz Cauchy inequality on these packing data. Furthermore $|\mu_E(a)-\mu_E(a_0)|=O(|a-a_0|)$ uniformly in such classes: the finite head of the Euclidean weights changes by $O(|a-a_0|)$, all later weights have this bound in absolute value, and $\sum m_i\le3d-1$. The first assertion about the Euclidean algorithm is made explicit in Lemma~\ref{lem:head-slopes} below.

The center gap $D_E(v_0-\mu_E(a_0))$ is a pairing with $F$. If positive it is at least $1/(2q)$. A class of this type attaining capacity on the specified side therefore needs simultaneously $|a-a_0|\ge c/d$ and $|a-a_0|\le C/d^2$, bounding its degree. The remaining classes, tied at the center, also have bounded original degree. After the fixed center moves a tied class pairs to zero with $H-E_1=(1;1,0,\ldots)$. A positive-degree exceptional class in these coordinates has leading multiplicity equal to its degree, so the square and $K$ identities force it to be $H-E_1-E_j$. The degree-zero possibilities are coordinate divisors away from index one. Undoing a fixed word acting on a finite head gives a uniform bound even for $j$ in the tail.

At rational points above volume an exceptional obstruction attaining capacity exists by the packing criterion and the uniform $O(d^{-2})$ bound. After sorting the source multiplicities, only finitely many lists have bounded degree. Each gives a piecewise affine function with finitely many pieces near $a_0$, since its finitely many source weights come from finitely many Euclidean comparisons. Continuity gives the same finite maximum on the whole side. It is a single affine piece after shrinking the side interval. This argument also shows the following fact: if a transverse lower bound holds on a side, some center-tied exceptional inequality must be violated at the volume tangent arbitrarily close to the center on that side. A finite class strict at the center stays strict at the tangent nearby.

\subsection*{Enumerating full fillings at a fixed rational candidate}
\begin{proposition}\label{prop:fixed-center}
For each reduced fraction $p/q\ge1$, the finite target presentations
that meet volume at the candidate $p/q$ belong, up to scaling and
target-only Cremona moves, to a finite, effectively enumerable set of
packing lists. For each list the full-filling test is exact.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:reduction} gives the integral normalization
$P=2(p+q)$, $V=4pq$, even for initially real weights. Reflect in the
three largest target entries whenever their sum exceeds the degree,
padding by zeros. These moves preserve every combined packing problem:
they act on the background entries and leave all source weights fixed.
For a full filling no entry can become negative, and each reflection
decreases the positive integral degree. Omit zeros from the resulting
reduced list $(b;b_1,\ldots,b_N)$.

If $N\le1$, put $A=b_1$ or $A=0$ for the empty list. Then
$(b-A)(b+A)=V$, so $b\le V$. If $N\ge2$, write $A\ge B\ge C$
for the largest entries, taking $C=0$ when $N=2$. The reduced-vector
inequality in the proof of Lemma~\ref{lem:reduction} yields
\[
 C\le V/P,\qquad A\le AB\le V/2+(V/P)^2 .
\]
Moreover $\sum_i b_i^2\le A(3b-P)$ gives $b\le3A+\sqrt V$,
and $N\le\sum_i b_i=3b-P$. Thus there are only finitely many
degrees and integer partitions to check. Retain those in reduced order
with square $V$ and anticanonical evaluation $P$.

For each retained list reduce the combined vector
$(b;b_1,\ldots,b_N,2W(q,p))$. Its square is zero and its
anticanonical evaluation is two. A negative entry excludes it;
otherwise integral descent ends at $(1;1,0,\ldots)$ by the
reduced-vector inequality. That fiber belongs to the closed packing
cone, so reversing the moves proves sufficiency. The test decides
volume contact for the numerical packing presentation. Identifying
which presentations arise from a given geometric class of targets is
a separate realization question.
\end{proof}

\section{Transverse obstructions from the last source weight}
\label{sec:terminal}

Suppose the center $a_0=p/q\ge1$ meets volume, with $p/q$ in lowest
terms. Throughout this section we use the normalization
$P=2(p+q)$, $V=4pq$, $v_0=1/(2q)$, and a fixed Cremona reduction of the
integral center
\[
       2qF=(b;b_i,2W(q,p))
             \quad\longmapsto\quad H-E_1=(1;1,0,\ldots,0).
\]
We allow zero padding. On a side $\sigma\in\{+1,-1\}$ contained in
$[1,\infty)$, write $a=(p+\sigma s)/q$ with $s>0$ small. Let
\[
 t(a)=\frac{p+qa}{4pq},\qquad
 Z(\lambda,a)=(\lambda b;\lambda b_i,W(1,a)).
\]
The function $t$ is tangent to $v(a)=\sqrt{a/V}$ at $p/q$.
We call the first $|W(q,p)|$ source weights the \emph{head}; this count
uses multiplicities. All center moves act only on the target and head
coordinates.

\begin{lemma}\label{lem:head-slopes}
On either side, the source weights following the head are $W(s,h)$,
where $h=1/q+cs$ is exactly the last head weight for some rational $c$.
The transformed tangent head, including the target coordinates, is
\[
 (v_0+sD;v_0+s(D-1),s\beta_1,\ldots,s\beta_m).
\]
In particular $c_X(a)\ge t(a)$. If some $\beta_i$ is outside $[0,1]$,
then $c_X(a)\ge t(a)+\eta s$ on this side for a constant $\eta>0$.
\end{lemma}
\begin{proof}
Use subtractive Euclid on $(q,p+\sigma s)$ up to the length of
$W(q,p)$. Before the last subtraction the comparisons have a fixed
one-sided outcome for small $s$, and the two residual lengths at the
center are both one. At the last subtraction their smaller length is
recorded as the last head weight, and is retained as the longer of the
two residual sides. The shorter residual side is the absolute value of
a primitive integral linear form on the two inputs: the Euclidean
coordinate changes are unimodular. The form vanishes at $(q,p)$, so
its value has magnitude $qs$. Dividing by $q$ gives the asserted
$W(s,h)$, with $h$ affine and $h(0)=1/q$. This argument also applies
to $p=q=1$ on its right.

At the tangent the square of the entire packing vector equals
$Vt(a)^2-a=s^2/V$. Write the leading transformed head entries as
$v_0+sD,v_0+sD_1$. Subtract the tail square $s h$ from the head square.
Comparing the coefficients of $s$ gives
$2v_0(D-D_1)=1/q$, hence $D-D_1=1$. The first tail weight is $s$.
The line through its center and that of the leading head entry thus
has zero area at the tangent. At a general dilation $\lambda$ its area
equals $V(\lambda-t(a))$: the degree minus leading entry is the pairing
with $H-E_1$, which, before reduction, is $2qF$ and pairs with
$(b;b_i,0)$ to give $V$. This exceptional line gives $c_X(a)\ge t(a)$.

If $\beta_i<0$, the corresponding coordinate divisor has area
$s\beta_i<0$ at the tangent. If $\beta_i>1$, the line through its center
and the leading one has area $s(1-\beta_i)<0$. These are fixed
exceptional classes after undoing the head moves. Their areas are
affine in $\lambda$ with constant slope. Since arbitrarily large
target dilations are feasible, the slope of a violated inequality is
positive. It follows that the required dilation exceeds $t(a)$ by at
least a positive constant times $s$.
\end{proof}

\begin{figure}[htbp]\centering
\includegraphics[width=.80\linewidth]{figures/terminal.pdf}
\caption{The last division for $p/q=5/2$, drawn before dividing the lengths by $q=2$. Remove two squares of side $2$ from the rectangle with sides $2$ and $5\pm s$. At the center there are two unit squares. On the left the earlier weight $2$ exceeds the two final widths $1-s$ by $2s$ in total. On the right the last two widths differ by $2s$. In both cases the hatched strip has short side $s$ after normalization.}\label{fig:terminal}
\end{figure}

Let $E_*$ denote the original exceptional divisor of the last head
weight. Its area before reduction is $h$. In what follows the same
letter for a class and its transform indicates that pairings are
preserved. The class $A$ used below is an integral lattice vector;
its numerical identities do not require it to be exceptional.

\begin{lemma}\label{lem:terminal-relation}
If $q>1$, there exist, on each side, distinct head indices
$j,i_1,\ldots,i_k$ with $*\in\{i_1,\ldots,i_k\}$ such that
\[
         A=E_j-\sum_{h=1}^k E_{i_h}
\]
has area $s$ at the tangent. The same assertion holds on the left if
$q=1$ and $p\ge2$. In all cases $A$ has area zero at the center,
$K(A)=A^2+2$, and $E_*\cdot A=1$.
\end{lemma}
\begin{proof}
First let $q>1$. In ordinary Euclid on $(q,p)$ the last division is
$x=My$ with $y=1$ and integer $M\ge2$. There is a preceding division,
since $q>1$ and $p,q$ are coprime. Its divisor $x$ has therefore
appeared at least once as a recorded weight before the final block of
$M$ copies of $y$. All divisions preceding the last have positive
remainder at the center and persist for sufficiently small $s$.
Let $x(s),y(s)$ be the resulting pair before the last block for
$(q,p+\sigma s)$. The two side forms are a unimodular pair.
Consequently $x(s)-My(s)$ is the value of a primitive integral form
vanishing at $(q,p)$ and equals $\pm qs$.

When $x(s)-My(s)>0$, the last $M$ head entries are all $y(s)$.
Subtract their sum from the earlier recorded copy of $x(s)$ to obtain
$qs$. When $x(s)-My(s)<0$, the final $M$ entries are $M-1$ copies of
$y(s)$ followed by $x(s)-(M-1)y(s)$. Subtract the last entry from
one of these $M-1$ copies to obtain $qs$. Division by $q$ gives the
asserted relation for $W(1,a)$.

For $q=1$ and $a=p-s$ the $p$ head entries are $p-1$ copies of one
followed by $1-s$. Their last two entries have difference $s$.
In every case the last index occurs once with negative sign, giving
$E_*\cdot A=1$. The remaining identities follow from
$A^2=-1-k$ and $K(A)=1-k$.
\end{proof}

\begin{theorem}\label{thm:terminal}
At a rational center meeting volume, each side for $q>1$, and the left
side for $q=1$, $p\ge2$, admits a fixed transverse obstruction.
\end{theorem}
\begin{proof}
Fix such a side and suppose $0\le\beta_i\le1$ for every $i$.
In reduced coordinates the divisor of the last head weight has the
form
\[
              E_*=(d_*;d_*-2,e_1,\ldots,e_m).
\]
Indeed its pairing with $H-E_1$ is $2$, since its original center weight was $1/q$. Let $Y$ denote the transformed tangent head at the specified $s$. Its pairing with $H-E_1$ is $s$, so $Y-(s/2)E_*$ lies in $(H-E_1)^\perp$. On this perpendicular space the Lorentz square is minus the Euclidean squared norm of the coordinates after the first multiplicity. Since $Y\cdot E_*=h$, $E_*^2=-1$, and the omitted tail has square $sh$, we obtain
\[
 -s^2\sum_i(\beta_i-e_i/2)^2=(Y-(s/2)E_*)^2
       =Y^2-sh-s^2/4=s^2/V-s^2/4 .
\]
Thus
\begin{equation}
 \sum_i(\beta_i-e_i/2)^2=\tfrac14-1/V<\tfrac14.
 \label{eq:terminal-distance}
\end{equation}
In particular, whenever $\beta_i$ equals $0$ or $1$, integrality gives
$e_i=2\beta_i$.

Take the class $A$ from Lemma~\ref{lem:terminal-relation}. Its area at
the center vanishes, so in reduced coordinates $A=(d;d,m_1,\ldots,m_m)$
with integral entries. Since $K(A)=A^2+2$, one has
$d=1-\sum_i m_i(m_i-1)/2$. Its area $s$ at the tangent gives
$d-\sum_i\beta_i m_i=1$. Combining these identities gives
\[
    \sum_i\bigl(m_i(m_i-1)/2+\beta_i m_i\bigr)=0.
\]
Every summand is nonnegative for integral $m_i$ and
$0\le\beta_i\le1$. It vanishes only for $m_i=0$, for $m_i=1$ with
$\beta_i=0$, or for $m_i=-1$ with $\beta_i=1$. Consequently
$e_i m_i=2\beta_i m_i$ for every $i$, by
\eqref{eq:terminal-distance}. The intersection product in reduced
coordinates now gives
\[
       E_*\cdot A=2d-\sum_i e_i m_i
                 =2\bigl(d-\sum_i\beta_i m_i\bigr)=2.
\]
The original source coordinates gave $E_*\cdot A=1$, a contradiction.
Some $\beta_i$ therefore lies outside $[0,1]$. The last assertion of
Lemma~\ref{lem:head-slopes} supplies the required transverse obstruction.
\end{proof}

\section{The right side of an integral full filling}
\label{sec:integer}

\begin{theorem}\label{thm:integer-right}
Suppose an integral candidate $a_0=p\ge1$ meets volume, in the
normalization $V=4p$, $P=2(p+1)$. Then
\[
 c_X(a)\le t(a):=\frac{p+a}{4p}\qquad(a\ge p),
\]
with equality on a right neighborhood of $p$.
\end{theorem}

\begin{proof}
For $0\le s<1$ write
\[
 E_s=E\bigl(2(1-s),2p(1+s)\bigr),\qquad
 a=p\frac{1+s}{1-s}.
\]
Then $E_s=E(1,a)/t(a)$, and $E_0$ meets the embedding infimum in $X$.
For every integer $T\ge0$ put
\[
 B_s(T)=\#\{(i,j)\in\mathbb Z_{\ge0}^2:
                     (1-s)i+p(1+s)j\le T/2\},
 \qquad B_{0+}(T)=\lim_{s\downarrow0} B_s(T).
\]
This limit exists because only finitely many labels can occur near
$s=0$. The function $B_{0+}$ is nondecreasing in $T$.

First we show that $B_{0+}(T)$ satisfies all the target packing tests.
Write $w=(b;b_1,\ldots,b_N)$ for the integral target data.
For $D=(d;m_1,\ldots,m_N)$ nonnegative integral put
$T_D=\langle w,D\rangle$ and $I(D)=(D^2+K(D))/2$.
The sharp ball-packing count in Proposition~\ref{prop:blowupcount}
says precisely that an ellipsoid $E$ satisfies the packing criterion
when $\#\{k:c_k(E)\le T_D\}\ge I(D)+1$ for every such $D$ with
$I(D)\ge0$. The same index formula applies to negative weight expansions
and to products: all have the combined ball-packing presentation of
the first section. Fix one such $D$ and write $T=T_D\ge0$.
Volume contact yields $I(D)+1\le B_0(T)$. If $T$ is odd then $E_0$
has no label of action $T$, so $B_0(T)=B_{0+}(T)$.

Suppose $T=2h$. Write $h=pk+r$ with $0\le r<p$ and append $p$
multiplicities $v_1,\ldots,v_p$ to $D$, of which $r$ equal $k+1$
and $p-r$ equal $k$. Denote the resulting vector by $D'$.
It pairs to zero with the integral center $(w;2,\ldots,2)$, since
$\sum_jv_j=h$. After the fixed center reduction this center equals
$H-E_1$, so $D'$ has coordinates $(l;l,x_1,\ldots,x_m)$ with all
$x_i$ integers. In these coordinates consider the original exceptional
divisor $E_*$ of a source coordinate with $v_j=k$.
Its pairing with the center equals $2$, and its pairing with $D'$
equals $k$. Thus
\[
 E_*=(d_*;d_*-2,e_1,\ldots,e_m),\qquad
                       k=2l-\sum_i e_i x_i.
\]
Each $e_i$ is in $\{0,1,2\}$. Indeed $E_*$ is an exceptional class
of fiber pairing $2$, whereas a coordinate divisor has fiber pairing
$0$ or $1$. Hence $E_*$ has positive degree and nonnegative
multiplicities. To see the upper bound, perform a Cremona move on the
leading multiplicity, $i$, and one further multiplicity, padding a zero
if needed. This move fixes $H-E_1$, so the resulting exceptional class
still has positive degree. Its multiplicity in the third chosen
position is $d_*-(d_*-2)-e_i=2-e_i\ge0$.

For any integer $x_i$ and $0\le e_i\le2$ one has
$x_i(e_i-1)-x_i^2\le0$. It follows that
\[
 2I(D')=2l-\sum_i(x_i^2+x_i)
       =k+\sum_i\bigl(x_i(e_i-1)-x_i^2\bigr)\le k.
\]
Intersection and $K$ are preserved under reduction. In the original
coordinates this gives
\[
 I(D)\le \sum_{j=1}^p\frac{v_j(v_j+1)}2+
                     \lfloor k/2\rfloor
       =\frac{p k(k+1)}2+(k+1)r+\lfloor k/2\rfloor .
\]
The right-hand side equals $B_{0+}(2h)-1$. In fact the number of
labels with $i+pj<h$ is $pk(k+1)/2+(k+1)r$, by summing rows.
Of the labels $i+pj=h$, the ones retained for small $s>0$ are those
with $pj\le i$, or $j\le\lfloor h/(2p)\rfloor=\lfloor k/2\rfloor$.
This proves $B_{0+}(T_D)\ge I(D)+1$ in every case.

It remains to compare $B_s$ with this right limit. Fix $T$ and put
$L=T/2$, $M=\lfloor L/p\rfloor$, $u=s/(1-s)$.
For $0\le j\le M$ the upper bound for $i$ in row $j$ is
$L-pj+u x_j$, where $x_j=L-2pj$. Pair rows $j$ and $M-j$.
Their offsets $x,y$ satisfy $x+y=2(L-pM)\ge0$.
If $T$ is odd, the limiting row count is $\lfloor L\rfloor-pj+1$.
The changes in the paired rows sum to at least
\[
          \lfloor\tfrac12+ux\rfloor+
          \lfloor\tfrac12+uy\rfloor\ge0.
\]
A negative value for the computed row count is replaced by zero, which
preserves this lower bound. If $T$ is even, the limiting count is
$L-pj+1-\mathbf1_{x_j<0}$. When one offset is negative, the two floors
$\lfloor ux\rfloor+\lfloor uy\rfloor$ sum to at least $-1$, the loss
already included in this limiting count. If both offsets are nonnegative
there is no loss. A middle row paired with itself has nonnegative offset
and also satisfies the bound. Rows beyond $M$ contribute nothing to the
limiting count. We have proved $B_s(T)\ge B_{0+}(T)$ for all
$0<s<1$ and every nonnegative integer $T$.

Consequently $B_s(T_D)\ge I(D)+1$ for every packing test. The sharp
criterion embeds $E_s$ into $X$ in the infimum sense, proving the
global upper bound. Lemma~\ref{lem:head-slopes} gives the matching
lower bound for $a$ sufficiently close to $p$.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:rational}.}
A staircase at a rational candidate would require volume contact by the accumulation theorem. For a noninteger, Theorem~\ref{thm:terminal} and the finite-degree argument give one affine segment on each side. At an integer greater than one the same argument applies on the left, and Theorem~\ref{thm:integer-right} handles the right. At one, only the right side belongs to the domain.\hfill$\square$
\subsection*{Two exact graphs near integer centers}
Consider the polydisk $P(3,4)$. Its target vector is $(7;4,3)$, with $V=24$, $P=14$ and candidate $6$. Sorting after each Cremona move, the combined center reduces as
\[
 (7;4,3,2^6)\ \longmapsto\ (5;2^6,1)\ \longmapsto\
 (4;2^3,1^4)\ \longmapsto\ (2;1^4)\ \longmapsto\ (1;1).
\]
Thus $c_{P(3,4)}(6)=1/2$, and Theorem~\ref{thm:integer-right} bounds the graph above by $(a+6)/24$ for $a\ge6$. In fact
\[
                  c_{P(3,4)}(a)=(a+6)/24\qquad(6\le a\le7).
\]
For $6<a<7$, the source actions strictly below $a+6$ are $0,\ldots,12$ and $a,\ldots,a+5$, counted with multiplicity. Hence the zero-based nineteenth source capacity is $a+6$. The rectangle $(m,n)=(4,3)$ gives nineteenth target capacity at most $3m+4n=24$ by Hutchings' polydisk formula \cite[Theorem~1.4]{hutchquant}. Monotonicity gives the matching lower bound, including the endpoints by continuity.

A second example shows the two sides at once. The polygon with vertices $(0,0),(3,0),(2,2),(0,3)$ has weights $(4;1,1,1,1)$. Indeed the two triangular components cut off from the size-four triangle each have weights $(1,1)$. The candidate is $3$, and the combined center $(4;2^3,1^4)$ reduces to the fiber as above. For $2\le a\le3$ the two unit source weights give the line bound $4\lambda\ge2$, and monotonicity gives equality. For $a=3+\delta$, $0<\delta\le1$, the weights begin with three ones followed by $\delta$. Reflect first in the three ones and then in three of the four old weights $\lambda$. The new degree is $13\lambda-6$ and the unreflected old weight is $\lambda$. Its line with the $\delta$ weight gives $13\lambda-6\ge\lambda+\delta$. The global upper bound now gives
\[
 c_X(a)=
 \begin{cases}
  1/2& 2\le a\le3,\\
  (3+a)/12&3\le a\le4 .
 \end{cases}
\]

\section{A capacity count for rational blowups}
Let $X_B$ be a symplectic blowup of the projective plane with integral
blowup form $B=(b;b_1,\ldots,b_h)$ in a blowup basis, with all entries
positive and with their greatest common divisor equal to one. Use the
intersection form $D\cdot D'=dd'-\sum_i m_i m_i'$ on vectors
$D=(d;m_1,\ldots,m_h)$, and write $K(D)=3d-\sum_i m_i$,
$V=B^2>0$, and $P=K(B)$. For nonnegative integral $D$, put
\[
 T_D=B\cdot D,\qquad I(D)=\frac{D^2+K(D)}2.
\]
The index $I(D)$ is integral. For integers $T\ge0$ define
\[
 H_B(T)=1+\max\{I(D):D\in\mathbb Z_{\ge0}^{h+1},
                       \ I(D)\ge0,\ T_D\le T\}.
\]
The zero vector is admissible. Finiteness of the maximum follows in
the proof below.

\begin{proposition}\label{prop:blowupcount}
For any ellipsoid $E$ write $L_E(T)=\#\{k\ge0:c_k(E)\le T\}$.
The ellipsoid embeds into $X_B$ in the infimum convention if and only if
$L_E(T)\ge H_B(T)$ for every nonnegative integral $T$.
There are real constants $\gamma_0,\ldots,\gamma_{V-1}$ such that
for all sufficiently large integers $T$,
\[
              H_B(T)=\frac{T^2+PT}{2V}+\gamma_{T\bmod V}.
\]
\end{proposition}

\begin{proof}
First suppose the ellipsoid has rational eccentricity, and denote the
union of its weight balls by $W$. The weight-ball theorem for ellipsoids
in rational symplectic four-manifolds identifies embedding $E$ into
$X_B$ with packing $W$ into $X_B$
\cite[Theorem~4]{bho}. The blowup/ball-packing correspondence then
identifies this packing problem with packing $W\sqcup\bigsqcup_i B(b_i)$
into $B(b)$, in the closed packing cone. Indeed blowing up the added
balls gives the combined list of background and source sizes in the
blowup basis. Conversely a packing of the combined list produces the
prescribed target blowup on blowing up the background balls, by uniqueness
of the blowup form in that marked cohomology class. Passing to the closed
cone computes the embedding infimum: all slightly smaller source
weights are in the open cone by convexity, since an arbitrarily small
packing of the source balls exists in the given target.
We use $c_k(W)=c_k(E)$, the capacity identity for the positive weights of
a rational ellipsoid \cite[Theorem~1.4]{ccgfhr}, and sharpness of the ECH inequalities for finite
unions of balls into a ball
\cite[Propositions~1.5, 1.9 and Remark~1.10]{hutchquant}.

The ball has $c_j(B(b))=db$ for precisely the indices
$d(d+1)/2\le j\le d(d+3)/2$. Fix $D$ with $I(D)\ge0$.
In the disjoint-union capacity use total index $d(d+3)/2$ and assign
index $m_i(m_i+1)/2$ to the $i$th background ball. The remaining
index is $I(D)$. Thus the desired packing implies
\[
                     c_{I(D)}(E)\le T_D.
\]
In particular $T_D\ge0$ for all these $D$, by applying the necessity
to any sufficiently small source. Conversely, in any allocation of
indices for a total index of capacity $db$ in the target ball, let
$m_i b_i$ be the allocated capacity of background ball $i$.
The total index is at most $d(d+3)/2$, and its background indices are
at least $m_i(m_i+1)/2$. Thus the index for $W$ is at most $I(D)$,
and the displayed family of inequalities suffices for every ECH
inequality of the combined packing. The result extends to real
eccentricities by approximation by rational ellipsoids and continuity
of the capacities and the embedding infimum. Equivalently one can use
an exhaustion by slightly smaller rational ellipsoids for sufficiency.
Since the costs $T_D$ are nonnegative integers when $I(D)\ge0$,
these inequalities are precisely $L_E(T)\ge H_B(T)$ at integer $T$.

For each integer $t$, primitivity gives integral vectors satisfying
$B\cdot D=t$. As $D$ runs over those vectors without sign restrictions,
$w=D-(t/V)B$ runs over a translate of the lattice
$B^\perp\cap\mathbb Z^{h+1}$. This translate depends only on
$t\bmod V$, since $D\mapsto D+B$ changes $t$ by $V$ and fixes $w$.
We have exactly
\[
           2I(D)=\frac{t^2+Pt}{V}+w^2+K(w).
\]
The intersection form is negative definite on $B^\perp$.
Thus $w^2+K(w)$ attains a finite maximum on each translate. On every
residue choose one maximizer. Its lifts $(t/V)B+w$ have nonnegative
entries for sufficiently large $t$, since every entry of $B$ is
positive. The maximum over vectors of exact cost $t$ is therefore
$(t^2+Pt)/(2V)$ plus a residue-dependent constant, with the
restriction $I(D)\ge0$ automatic at the maximizer for all large $t$.
The same upper estimate holds at the finitely many small nonnegative
costs with feasible vectors. This proves the finiteness assertion.
The quadratic main term has successive differences tending to
infinity, so for all large $T$ the maximum over $0\le t\le T$ is
attained at $t=T$. Adding one proves the stated formula.
\end{proof}

For a finite integral negative weight expansion of a convex toric
domain, and for a product with its ball-packing presentation, the
same proof applies: use the toric packing equivalence \cite[(2.18)]{cg} and, for the closed product, \cite[Theorem~1.4]{cg}. This justifies the combined packing criterion even when the background list lies on a wall of the closed cone. The index computation then proceeds unchanged. In particular the indexed
tests used in Theorem~\ref{thm:integer-right} apply to all three
target presentations.

\section{Divisibility and the classification of rational targets}
\label{sec:rational-geometry}

Suppose that the target weights are commensurable and that an irrational
candidate $a_0\ge1$ meets volume. Every staircase for a commensurable
target supplies such a candidate by the accumulation theorem and
Theorem~\ref{thm:rational}. Scale the target weights to primitive integers
$B=(b;b_1,\ldots,b_h)$, omitting zero entries. Put $V=B^2$ and
$P=K(B)$. The defining equation for $a_0$ and volume contact give a full filling with axes
\[
 u=\sqrt{V/a_0},\qquad v=\sqrt{Va_0},\qquad u+v=P,\quad uv=V .
\]
In particular $P$ is a positive integer. Write
\[
 L(T)=\#\{(i,j)\in\Z_{\ge0}^2:ui+vj\le T\},\qquad
 d(T)=L(T)-\frac{T^2+PT}{2V}.
\]
For a closed projective-plane blowup, Proposition~\ref{prop:blowupcount}
and volume contact bound $d(T)$ below at integer $T$. For a rational
convex toric domain the same bound follows from ECH monotonicity at
volume contact and the capacity-count formula
\cite[(6.1)--(6.4)]{cg}. This includes the rectangle representing a
product of spheres. All these bounds apply with the embedding
infimum convention by continuity of the ellipsoid capacities.

\begin{lemma}\label{lem:perimeter-divisibility}
If $d(T)$ is bounded below on the nonnegative integers, then $V$
divides $P$.
\end{lemma}
\begin{proof}
Set $x=1/u$, $y=1/v$ and $\beta=x+y=P/V$. Since $xy=1/V$ and $v/u$
is irrational, $x,y$ are real quadratic conjugates. Define
$g(k)=\{kx\}+\{ky\}-1$ for $k\ge0$, with $g(0)=-1$. For
$T=PN+r$ and $0\le r<P$, use the layer decomposition of Cristofaro-Gardiner, Li and Stanley \cite[(2.1)]{cgls}. Grouping lattice points by $\min(i,j)$ gives two coordinate-axis segments meeting at one point in each layer.
Their counts give
\[
 L(PN+r)=\sum_{j=0}^N
 \left(1+\lfloor(Pj+r)x\rfloor+\lfloor(Pj+r)y\rfloor\right).
\]
Subtracting the main term yields
\[
 d(PN+r)=\frac{\beta r(P-r)}{2P}-\sum_{j=0}^N g(Pj+r).
\]
Summing over all perimeter residues, including $k=0$ exactly once,
gives
\begin{equation}\label{eq:all-perimeter-residues}
 \sum_{r=0}^{P-1} d(PN+r)
 =\frac{\beta(P^2-1)}{12}+1
   -C_x(P(N+1)-1)-C_y(P(N+1)-1).
\end{equation}
If $\beta\notin\Z$, the positive excursions in
Theorem~\ref{thm:arithmetic} are unbounded on this progression.
The left side of \eqref{eq:all-perimeter-residues} is bounded below,
which gives a contradiction.
\end{proof}

\paragraph{A residue calculation.}
The rational ellipsoid target $E(1,4)$ has $P=6$, $V=4$, and candidate axes $3-\sqrt5,3+\sqrt5$. Their ratio has trace $7$. At a multiple of six the error is always $d(6n)=1$, since $g(6j)=0$ for $j>0$. The trace of the reciprocal axes, on the other hand, is $3/2$. Equation~\eqref{eq:all-perimeter-residues} therefore implies that the minimum over the six residues is unbounded below. This example lies in the ellipsoid classification of \cite{special}.
\begin{figure}[htbp]\centering
\includegraphics[width=.90\linewidth]{figures/residues.pdf}
\caption{The multiples of the perimeter miss the obstruction for $E(1,4)$. The solid curve shows the minimum over six consecutive thresholds. The plotted values are exact floor counts. Unboundedness follows from \eqref{eq:all-perimeter-residues}.}\label{fig:res}
\end{figure}

\subsection*{Moment polygons}
For the primitive toric weights, the moment region $\Omega$ is a
lattice polygon with $V=2\operatorname{area}(\Omega)$ and
$P=\#(\partial\Omega\cap\Z^2)$ \cite[\S6]{cg}. The positive integer
$m=P/V$ gives the lattice polygon $m\Omega$ with normalized area
$m^2V$ and boundary lattice count $mP$. These quantities are equal, so
Pick's theorem gives exactly one interior lattice point. Translate that point to the origin. Joining it to the consecutive boundary lattice points triangulates the polygon into lattice triangles. There are as many triangles as boundary points. Their normalized areas are positive integers summing to that same number, so each is one. Thus every edge lies at lattice distance one from the origin, which proves reflexivity. This is the Pick-theorem step proposed in \cite[\S6]{cg}. The sixteen integral affine
classes of reflexive polygons include the twelve in
\cite[Figure~1.10]{cg}. The other four have reduced weights
$(3;1^5)$ or $(3;1^6)$ \cite[Remark~5.21]{cg}, where exponents denote
repetition. Their values of $P^2/V$ are $4$ and $3$, respectively.
Neither gives the required irrational root $a_0>1$.
Conversely \cite[Theorem~1.19]{cg} gives the staircases of all twelve
listed polygons.

\subsection*{Closed rational surfaces}
For a projective-plane blowup, rescale the primitive weight list $B$
by $m=P/V$ and denote the new list by $S$. Then
\[
 S^2=K(S)=P^2/V=2+a_0+a_0^{-1}>4 .
\]
Its common integral value is at least five. A symplectic blowup form
has positive area on every exceptional class, and a target-only
Cremona reduction preserves this property. With at least three
entries after the semicolon, reflect the three largest whenever their
sum exceeds the degree. Every such reflection lowers the integral
degree and preserves the forward positive cone, so the algorithm
terminates with positive entries and a reduced list. With two entries
$A,B$, the exceptional line $H-E_1-E_2$ gives the strict inequality
$d>A+B$ for the degree $d$. With one entry $A$, positive square gives
$d>A$.

Write $S=(d;s_1,\ldots,s_N)$ in reduced order. For $N\ge3$, let
$A\ge B\ge C\ge1$ be the three largest entries. Since
$s_i^2\le Cs_i$ for $i\ge3$, we have
\[
 S^2\ge d^2-A^2-B^2-C\bigl(3d-K(S)-A-B\bigr)
       \ge C K(S)+2(AB-C^2).
\]
The middle expression is strictly increasing for $d\ge A+B+C$;
evaluating at $d=A+B+C$ gives the right side. Since $S^2=K(S)>0$,
equality is necessary throughout. Thus $A=B=C=1$, $d=3$, and
$9-N=S^2\ge5$.

For $N=2$ put $h=d-A-B\ge1$. The equality $S^2=K(S)$ becomes
\[
 2\big((A-1)(B-1)-1\big)+h(2A+2B+h-3)=0.
\]
The second term is at least two and the first is at least minus two.
Equality forces $A=B=h=1$. For $N=1$ write $h=d-A\ge1$.
Then $(2h-2)A=h(3-h)$, which gives $h=2$, $A=1$. Finally $N=0$
gives $d=3$. The resulting projective-plane blowup forms are precisely
the monotone lists $(3;1^N)$ with $0\le N\le4$.

For an unblown product $S^2(A)\times S^2(B)$, the
rectangle presentation is $(A+B;A,B)$ \cite[Theorem~1.4]{cg}.
The same integral rescaling gives $S^2=K(S)$, with the rescaled areas
again denoted by $A,B$. This time $d=A+B$, so the displayed
two-entry identity becomes $(A-1)(B-1)=1$. Consequently
$A=B=2$. The product with equal areas and the five monotone
projective-plane blowups have staircases by
\cite[Theorems~1.4 and~1.19, Lemma~3.3]{cg}. This completes
Theorem~\ref{thm:classification}.

\section{Two-sided excursions for quadratic conjugates}
\label{sec:conjugates}
For a real irrational $t$ set
\[
 C_t(N)=\sum_{k=1}^{N}\bigl(\fr{kt}-\tfrac12\bigr),\qquad C_t(0)=0.
\]
Let $x,y$ be the two roots of an irreducible quadratic in $\Q[X]$ with positive discriminant. They are real and $x+y\in\Q$. Duke's theorem \cite[Theorem~1]{duke} implies that $|C_x(N)+C_y(N)|$ is unbounded if $x+y\notin\Z$. It applies even to arbitrary irrational arguments with this rational-sum property. The following statement controls the sign when the arguments are conjugate.

\medskip
\noindent\textbf{Signed excursion theorem.}
Let $S(N)=C_x(N)+C_y(N)$. If $x+y\in\Z$, then $S(N)=0$ for every $N$. If $x+y\notin\Z$, then
\[
 \limsup_{N\to\infty}S(N)=+\infty,\qquad
 \liminf_{N\to\infty}S(N)=-\infty .
\]
These conclusions hold on each fixed arithmetic progression of positive step.

\subsection*{The mean for conjugate arguments}
Beck's mean formula \cite{beck}, in the normalization of Borda \cite[Theorem~1.3 and p.~2017]{borda}, states
\[
 \frac1M\sum_{N=1}^{M}C_t(N)=E(t)\log M+O_t(1),\qquad
 E(t)=\lim_{j\to\infty}\frac{\sum_{i=1}^{j}(-1)^ia_i}{12\log q_j}.
\]
Here $t=[a_0;a_1,a_2,\dots]$ is quadratic irrational, and $p_j/q_j$ are its convergents.
Integer translations and negation give $E(t+1)=E(t)$ and $E(-t)=-E(t)$, by the corresponding exact identities for $C_t$. For $t>1$, the continued fraction of $1/t$ starts $[0;a_0,a_1,\dots]$, with denominator $p_j$ at index $j+1$. The alternating sum changes sign up to an additive constant, and $\log p_j=\log q_j+O_t(1)$. Thus $E(1/t)=-E(t)$. Inversion and negation give the same transformation rule on all real irrationals. Since the integer translations, negation and inversion generate the integral unimodular fractional linear transformations, we have
\[
 E(Mt)=\det(M)\,E(t)\qquad\bigl(M\in{\rm GL}_2(\Z)\bigr).
\]
The determinant is unchanged when the representing matrix is multiplied by $-1$.

By eventual periodicity choose $M\in{\rm GL}_2(\Z)$ making $z=Mx$ purely periodic, with expansion $[\overline{b_0,b_1,\dots,b_{\ell-1}}]$ and $b_i\ge1$. Its conjugate is $z'=My$. Let $D(b)=\left(\begin{smallmatrix}b&1\\1&0\end{smallmatrix}\right)$ and $B=D(b_0)\cdots D(b_{\ell-1})$. The lines spanned by $(z,1)$ and $(z',1)$ are eigenlines of $B$. The reversed word has period matrix $B^{\mathsf T}$. Its positive fixed point is $-1/z'$: the line perpendicular to $(z',1)$ is an eigenline of $B^{\mathsf T}$, and $-1<z'<0$ by reduction of a purely periodic quadratic. Thus $-1/z'$ has the reversed expansion.

For odd $\ell$, the alternating sums over two successive periods vanish. For even $\ell$, the signed sum over one full period of the continued fraction is $\sum_{i=0}^{\ell-1}(-1)^ib_i$. Reversing the period negates this number. The denominators in both expansions grow by the same exponential factor per period, the Perron eigenvalue of $B$ and $B^{\mathsf T}$. Indeed, the period products give their convergent numerators and denominators, and all these entries for whole periods have this principal growth. In either parity the formula for $E$ gives $E(-1/z')=-E(z)$. The transformation $t\mapsto-1/t$ has determinant $+1$, so $E(z')=-E(z)$ and then $E(y)=-E(x)$. In particular,
\[
 \frac1M\sum_{N=1}^{M}S(N)=O_x(1).                                      \tag{A}
\]

\subsection*{The rotation in blocks of the trace denominator}
Duke's proof \cite{duke} also groups terms using the denominator of the trace and interprets the result as a discrepancy for a rotation. Our use of the first moment is to turn a bound on one sign into an integrable solution of a translation equation. The contradiction below comes from the spacing of the jumps. Centered interval indicators and their sums under bounded-type rotations are also studied by Bromberg and Ulcigrai \cite{brom}.
Write $x+y=p/q$ in lowest terms, with $q>0$, and put $s_k=\fr{kp/q}$. Since $\fr{kx}$ is irrational for $k\ge1$, it differs from $s_k$, and
\[
 \fr{kx}+\fr{ky}-1=s_k-\mathbf 1_{[0,s_k)}(\fr{kx}).
\]
This proves the assertion for $q=1$. Suppose $q>1$. On $\T=\R/\Z$ with probability Lebesgue measure let $R(z)=z+\alpha$, $\alpha=\fr{qx}$. Let $I_r$ be the half-open circular interval of length $s_r$ starting at $-rx$ for $1\le r<q$. Define
\[
 f=\sum_{r=1}^{q-1}(s_r-\mathbf1_{I_r}),\qquad
 F_m=\sum_{j=0}^{m-1} f\circ R^j,\qquad H_m=S(qm).
\]
Grouping the original sums into blocks gives $H_m=F_m(0)$, including $H_0=0$. We have $\int f=0$. Each increment of $S$ has absolute value at most $1$. Thus (A) also bounds the signed averages $M^{-1}\sum_{j=0}^{M-1}H_j$: replacing each block of $q$ values of $S$ by its first value changes their mean by at most $q$.

\subsection*{A one-sided bound would yield an integrable transfer function}
If $H_j$ were bounded on either side, its bounded signed means would give $M^{-1}\sum_{j<M}|H_j|\le C$ for some $C$ independent of $M$. For instance $H_j\le B$ with $B\ge0$ gives $|H_j|\le2B-H_j$. For each fixed $m$ use equidistribution of the irrational rotation on the Riemann-integrable step function $|F_m|$ and the identity $F_m(R^j0)=H_{j+m}-H_j$. These give
\[
 \|F_m\|_1=\lim_{M\to\infty}\frac1M\sum_{j=0}^{M-1}|H_{j+m}-H_j|\le 2C .
\]
The inequality follows since the sum of $|H_{j+m}|$ over these $M$ values of $j$ is at most $C(M+m)$.

Let $Uh=h\circ R$. The signed measures with densities $g_K=K^{-1}\sum_{m=1}^{K} F_m$ have uniformly bounded variation. Take a weak-* convergent subsequence with limit $\mu$. The identity
\[
 g_K-Ug_K=f-\frac1K\sum_{m=1}^{K}U^mf
\]
has right-hand side tending to $f$ in $L^1$: approximate $f$ by zero-mean trigonometric polynomials and average the nonconstant characters. Translation of measures is weak-* continuous, hence $\mu-U\mu=f\,dz$. Taking absolutely continuous parts with respect to Lebesgue measure, which rotation preserves, gives $f=h-h\circ R$ almost everywhere for some $h\in L^1(\T)$. Along the convergent denominators $Q$ of $\alpha$, translation continuity in $L^1$ therefore gives
\[
 \|F_Q\|_1=\|h-h\circ R^Q\|_1\longrightarrow 0 .                         \tag{B}
\]

\subsection*{The jumps exclude an integrable transfer function}
The jumps of $F_m$ are at
\[
 -rx-j\alpha,\qquad s_r-rx-j\alpha\pmod1,\qquad
 1\le r<q,\quad 0\le j<m.
\]
They are distinct. For different pairs $(r,j)$ the integers $r+qj$ are distinct, and the differences of endpoints have the form $u x+v/q$ with $0<|u|<qm$ and $v\in\Z$. For the same pair the gap is $s_r\notin\Z$. Each jump has absolute size $1$. In fact their mutual circular distances are at least $c/m$ for a constant $c>0$ independent of $m$. For the same pair the distance is at least $1/q$, while for different pairs the bad approximability of $x$ gives
\[
 \|ux+v/q\|_{\R/\Z}\ge q^{-1}\|qux\|_{\R/\Z}
 \ge \frac{c_x}{q^2|u|}\ge\frac{c_x}{q^3m}.
\]
On either side of each jump take an interval of length $c/(3m)$. The resulting neighborhoods have disjoint interiors, and $F_m$ takes constant values $a,b$ on the two halves with $|a-b|=1$. Since $|a|+|b|\ge1$, each contributes at least $c/(3m)$ to $\|F_m\|_1$. The $2(q-1)m$ jumps give a uniform positive lower bound, contradicting (B). This excludes both kinds of one-sided bounds, proving the two excursions. Every positive integer is within a bounded distance of each fixed arithmetic progression of positive step. The bounded increments of $S$ give the final assertion.
\hfill$\square$

\section{A signed logarithmic gap for quadratic rotations}

Adamczewski studies discrepancy through substitution and self-similarity \cite{adam}. Ralston uses substitution to follow upper and lower extrema for the half-interval under a quadratic rotation \cite[Corollary~5.8]{ralston}. Here all cuts and the starting point may lie in the rotation's quadratic field. We construct the required finite partition from the two embeddings of that field. The last step is a maximum-mean-cycle argument, the sign-reversed version of the graph invariant studied by Karp \cite{karp}.

\paragraph{Proposition.}
Let $\alpha\in(0,1)$ be quadratic irrational, let $x\in\mathbb Q(\alpha)$,
and let $f$ be a right-continuous, rational-valued step function on
$\mathbb R/\mathbb Z$, of mean zero, whose jump points belong to
$\mathbb Q(\alpha)$ modulo $1$. Write
\[
  F_m(x)=\sum_{j=0}^{m-1} f(x+j\alpha).
\]
If the sequence $F_m(x)$ is unbounded above, then
$F_m(x)>c\log m$ for infinitely many $m$, for some $c>0$.
The same assertion holds for $-F_m(x)$. In addition,
$|F_m(x)|=O_f(\log(2+m))$, with the implied constant allowed to depend
on $\alpha$.

\paragraph{Proof.}
Translate the jump points by $-x$ to arrange $x=0$, and multiply $f$
by a common denominator so its values are integers. Denote by $E$ a
finite set of real representatives for the jump points, and put
$L=\mathbb Z+\alpha\mathbb Z$. There is an integer $D>0$ with
$E\subset D^{-1}L$. Write $v\mapsto v'$ for conjugation in
$\mathbb Q(\alpha)$.

\emph{Two block lengths.}
Choose an index $j$ in the periodic part of the continued fraction of
$\alpha$ and a positive even multiple $b$ of its period. With
$p_k/q_k$ denoting the convergents, put
\[
 B_j=\begin{pmatrix}p_j&p_{j-1}\\q_j&q_{j-1}\end{pmatrix}.
\]
Periodicity gives $B_{j+nb}=B_jM^n$, with a nonnegative unimodular
integer matrix $M$ of determinant $1$ and a real eigenvalue $\lambda>1$.
Its other eigenvalue is $\lambda^{-1}$. Indeed, the period matrix is
a product of the continued-fraction matrices
$\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$, and a
positive even period gives a positive hyperbolic product. The integer
matrix $T=B_j M B_j^{-1}$ fixes the line spanned by $(\alpha,1)$,
with expanding eigenvalue $\lambda$, since its iterates applied to the
columns of $B_j$ give the convergents. Thus the linear form
$(p,q)\mapsto q\alpha-p$ is multiplied by $\lambda^{-1}$ under $T$.
In particular $\lambda^{\pm1}L=L$ and $\lambda'=\lambda^{-1}$.
By enlarging $b$ we may assume multiplication by $\lambda$ acts
trivially on the finite group $D^{-1}L/L$.

Let $(P_{n,t},Q_{n,t})$, for $t=0,1$, be the columns of $B_{j+nb}$.
There are constants $d_t,A_t,B_t$ such that
\[
  Q_{n,t}\alpha-P_{n,t}=d_t\lambda^{-n},\qquad
  Q_{n,t}=A_t\lambda^n+B_t\lambda^{-n},
\]
with $A_t>0$. Fix, for each $t$, an ordering of the multiset containing
$M_{ut}$ copies of $u$ for $u=0,1$. A block of $Q_{n,t}$ successive
rotation iterates splits, in this order, into blocks of lengths
$Q_{n-1,u}$. If the parent begins at $\lambda^{-n}y$, a child begins,
modulo~$1$, at $\lambda^{-(n-1)}(y/\lambda+d)$, where $d$ is the sum
of the $d_u$ over earlier siblings. Only finitely many $d$ occur. Choose
$B>0$ with $B/\lambda+\max|d|<B$, and allow $y$ in $[-B,B)$.
All child offsets are then allowed.

\emph{A stationary finite partition.}
For each type $t$ consider the word of successive $f$-values on a
$Q_{n,t}$-block starting at $\lambda^{-n}y$. As $y$ varies, this word
is constant on the half-open cells cut out in $[-B,B)$ by
\[
   y=\lambda^n(e-k\alpha+a),\qquad e\in E,\quad
   0\leq k<Q_{n,t},\quad a\in\mathbb Z.
\]
There is a finite list of possible cuts across all $n$. Each lies in
$D^{-1}L$, has absolute value at most $B$, and has conjugate bounded
independently of $n$: the condition on $y$ gives $|a|=O(Q_{n,t}+1)$,
and conjugation changes the prefactor to $\lambda^{-n}$. The embedding
$v\mapsto(v,v')$ sends $D^{-1}L$ to a lattice in $\mathbb R^2$.

In fact for each $t$ the partition is independent of $n$ for all large~$n$.
For each candidate $y$ and each $e\in E$, the requirement
$e-\lambda^{-n}y\in L$ is independent of $n$ by our choice of $b$.
When it holds, the coefficient of $\alpha$ in this element of $L$ is
\[
  k_n=\frac{e-e'-\lambda^{-n}y+\lambda^n y'}{\alpha-\alpha'}.
\]
Each of the tests $k_n\geq0$ and $Q_{n,t}-k_n>0$ is eventually
constant: the expression on the left is of the form
$a\lambda^n+b+c\lambda^{-n}$, which has eventual constant sign or
vanishes identically. This proves the assertion.

A state is now a pair consisting of $t$ and a stationary cell for that
type. The states of its successive children are uniquely determined
and independent of $n$. Indeed, each child offset map is the fixed
increasing affine map $y\mapsto y/\lambda+d$ above. The preimage of
an interior cut of a child is already a cut of the parent, since a
rotation iterate in the child is a rotation iterate in the parent.
The endpoints of the allowed offset range cannot create an interior
cut by the strict choice of $B$. Half-open cells also handle
starting points on cuts. Thus the words on the states obey a fixed
concatenation rule for all sufficiently large levels.

\emph{Block weights and prefix maxima.}
For each state $i$, let $W_{n,i}$ be the sum of its word at level $n$.
By Denjoy--Koksma, $|W_{n,i}|\leq \operatorname{Var}(f)$: every
$Q_{n,t}$ is a convergent denominator and $f$ has mean zero. All
$W_{n,i}$ are integers. The finite vector $W_n$ therefore takes just
finitely many values. The fixed concatenation rule computes
$W_n$ from $W_{n-1}$, so $W_n$ is eventually periodic, say with period
$h$.

Let $U_{n,i}$ be the maximum of all prefix sums of the word on state
$i$, allowing the empty prefix. If its successive child states are
$i_1,\dots,i_s$, then
\[
  U_{n,i}=\max_{1\le v\le s}\left(
    \sum_{u<v}W_{n-1,i_u}+U_{n-1,i_v}\right).
\]
Above a fixed level $n_0$, the edge weights in this recurrence depend
only on $n\bmod h$. Use the finite directed graph of pairs
$(i,n\bmod h)$, with one edge to the corresponding child at the
preceding phase for each choice of $v$. Iterating the recurrence gives
the maximum weight of a path of length $n-n_0$ plus the terminal
value $U_{n_0,i'}$.

Take as root the type $t=0$ and its cell containing $y=0$.
Its successive words contain all finite prefixes of the orbit of $0$
as $Q_{n,0}\to\infty$. If the prefix maxima are unbounded on a
subsequence of one root phase, a positive-weight directed cycle is
reachable from that root phase. Otherwise deleting cycles bounds
the weight of every path by the maximum weight of a simple path.
Fix a path to a positive cycle, and choose a terminal path from that
cycle to phase $n_0\bmod h$, which is possible since every state has a
child. Arbitrarily many traversals of the cycle can be inserted. The
result gives $U_{n,i}\geq c_1 n$ along an arithmetic progression,
for some $c_1>0$ and all sufficiently large $n$ in the progression.
The prefix length $m$ realizing each such bound satisfies
$m\leq Q_{n,0}=O(\lambda^n)$, so $F_m(0)>c\log m$ along a sequence
$m\to\infty$. Applying the same proof to $-f$ treats the lower
excursions. Finally, the continued fraction of $\alpha$ has bounded
partial quotients. The Ostrowski expansion of $m$ decomposes any
orbit segment into $O_\alpha(\log(2+m))$ convergent-denominator
blocks, each of bounded total weight by Denjoy--Koksma. This gives the
claimed upper bound.\hfill$\square$

\paragraph{Corollary (extremal envelopes).}
Under the assumptions of the proposition, there exist constants
$c_+,c_-\geq0$ such that, with either choice of sign,
\[
 \max_{0\leq m\leq N}\bigl(\pm F_m(x)\bigr)
       =c_\pm\log N+O_{\alpha,f,x}(1)
       \qquad(N\geq2).
\]
The coefficient $c_\pm$ is positive precisely when $\pm F_m(x)$ is
unbounded above. Restricting $m$ to a fixed arithmetic progression
of positive integer step preserves the coefficient, with a bounded
error that may also depend on the progression.

\paragraph{Proof.}
It suffices to work with the plus sign. Let $D_f$ be the positive
integer used to clear denominators in the values of $f$, so the
finite phased graph above computes prefix weights for $D_f f$.
Fix a root phase $s\pmod h$, and let $\mu_s$ be the maximum mean
edge weight of a directed cycle reachable from that root. At least
one such cycle exists, because every state has an outgoing edge.
The maximum is attained on a simple cycle and is rational.

Consider $n\equiv s\pmod h$ and $L=n-n_0$. The root prefix maximum
is the maximal weight of a path of length $L$, including the
bounded terminal payoff at level $n_0$. From any such path remove
closed subwalks until the remaining path is simple. Every removed
closed subwalk has mean at most $\mu_s$, and the length and weight
of the simple remainder are bounded independently of $L$. The
resulting upper bound is $\mu_s L+O(1)$. For the lower bound, use
a fixed path to a cycle of mean $\mu_s$ and follow that cycle for
all remaining steps, allowing a final partial circuit. This produces
a path of every sufficiently large required length, with weight
$\mu_s L+O(1)$. Its terminal phase is $n_0\bmod h$ automatically,
and the terminal payoff of any state in that phase is bounded.
Thus the maximum is $\mu_s n+O(1)$ on phase $s$.

Write $A_n$ for the maximum at the root, so
$A_n=D_f\max_{m\leq Q_{n,0}}F_m(x)$, including $m=0$.
The root words come from the same starting point and have increasing
lengths, hence $A_n\leq A_{n+1}$. Comparing the phase asymptotics
gives $\mu_s\leq\mu_{s+1}$ cyclically. All phases therefore have
the same coefficient $\mu$, which is nonnegative since $A_n\geq0$.
For $Q_{n,0}\leq N<Q_{n+1,0}$ the maximum for $D_f f$ lies between
$A_n$ and $A_{n+1}$. Since $\log N=n\log\lambda+O(1)$, this proves
the formula with $c_+=\mu/(D_f\log\lambda)$. It also proves the
criterion for positivity. Apply the same argument with $-f$ for
$c_-$.

Finally, $|F_{m+1}(x)-F_m(x)|\leq\|f\|_\infty$. For any progression
$m=r+dk$ with $0\leq r<d$ and $k\geq0$, every $m\in[0,N]\cap\mathbb Z$
lies within $d$ of a progression index in $[0,N]$ when $N\geq r$.
The unrestricted and restricted maxima therefore differ by at most
$d\|f\|_\infty$.\hfill$\square$

\paragraph{Proof of Theorem~\ref{thm:arithmetic}.}
In Section~\ref{sec:conjugates} the rotation by the trace denominator times $x$ has a rational-valued step function of mean zero. Its cuts and starting point belong to the quadratic field. For nonintegral trace both signs are unbounded. The preceding corollary gives positive logarithmic coefficients for both signs on block endpoints. Passing from $m$ to $\lfloor N/q\rfloor$ changes the logarithm by a bounded amount. The original sums change by at most $q$ between block endpoints, so their maxima have the same coefficients. Bounded increments give the arithmetic-progression statement.\hfill$\square$
\appendix
\section{Which polydisks fill at a rational candidate?}\label{sec:polydisks}

For a polydisk $P(A,B)$ with positive disk areas $A,B$, write $c_{A,B}(z)$ for the infimum of the dilation parameters of the target admitting a symplectic embedding of $E(1,z)$. The prospective accumulation point is the larger root of
\[
 \frac{(1+z)^2}{z}=\frac{2(A+B)^2}{AB}.
\]
The terminology refers to \cite[Theorem~1.13]{cg}: an infinite staircase must accumulate at this point, and the embedding function must attain the lower bound $\sqrt{z/(2AB)}$ there. We consider this latter equality, whether or not a staircase exists. The smallest possible root on $z\ge1$ is $3+2\sqrt2$, attained at the square.

\begin{theorem}\label{th:main}
Suppose the prospective accumulation point of $P(A,B)$ is rational. The target attains the volume bound there if and only if, up to scaling and interchanging $A,B$, it belongs to the following sequence. Start with $(p,q)=(6,1)$, iterate $(p,q)\mapsto(6p-q,p)$, and take the rectangle with sides
\[
 \frac{p+q-1}{2},\qquad \frac{p+q+1}{2}.
\]
Its prospective accumulation point is $p/q$.
\end{theorem}
The target aspect ratios $A/B$ in this theorem, ordered so that $A>B$, are the finite limits, for fixed $k\ge1$ and $n\to\infty$, of the irrational staircase parameters $L_{n,k}$ from \cite[Theorem~1.9 and Proposition~4.14]{usher}. Sufficiency also follows from these results by continuity: the prospective root is continuous in the aspect ratio, and for $\beta'\ge\beta$ inclusions give $(\beta/\beta')c_{1,\beta}\le c_{1,\beta'}\le c_{1,\beta}$, uniformly on compact eccentricity intervals. Thus volume equality at the staircase parameters passes to their limits. The new assertion is necessity. Magill, Pires and Weiler \cite[Theorem~1.2.1 and Remark~1.2.2]{mpw} treated the same candidate eccentricities for one-point blowups of the projective plane. The symmetries for Hirzebruch surfaces were developed by Magill and McDuff \cite{mm}, and the generating-triple mutations by Magill, McDuff and Weiler \cite{mmw}. Magill, Pires and Weiler treat the odd mutation trees and discuss their possible application to polydisks in \cite[Remarks~2.2.1 and 3.1.7]{mpw}.

Fix the reduced fraction $z=p/q$. By scaling and swapping the target we arrange
\[
 A+B=p+q,\qquad AB=2pq,\qquad A\ge B.
\]
The second equation follows from the first and the accumulation equation. Put
\[
 H(p,q)=p^2-6pq+q^2,\qquad D=A-B=\sqrt{H(p,q)}.
\]
No integrality of $A,B$ or $D$ is assumed. At volume the embedding question is whether the area-normalized $E(2q,2p)$ fills $P(A,B)$, in the closure sense. Let $W(s,t)$ denote the square sizes in the Euclidean weight expansion of a rectangle with sides $s,t$. In the $S^2\times S^2$ ball-packing basis, the corresponding class is $(A,B;2W(q,p))$. In the projective-plane basis, after a zero-size stabilization, it is $(A+B;A,B,2W(q,p))$. The ball-packing criterion and its invariance under Cremona moves apply to these real vectors in the closed packing cone \cite[Sections~2.2--2.3]{usher}. A projective-plane Cremona move adds the degree minus the three selected multiplicities to the degree and those three entries.

\subsection{Two symmetries of the full-filling test}
For $z>3+2\sqrt2$ define $S(z)=6-1/z$. When $z>6$, also define $R(z)=6+1/(z-6)$.
\begin{lemma}\label{lem:sym}
The normalized center at $z$ fills if and only if the center at $S(z)$ fills. For $z>6$, it fills if and only if the center at $R(z)$ fills.
\end{lemma}
\begin{proof}
For $S$, the new pair is $(6p-q,p)$ and $H$ is unchanged. Its target sides are $A+k,B+k$, $k=3p-q$. This is a special case of Usher's Brahmagupta equivalence \cite[Proposition~2.12]{usher}; here is a direct verification valid also for real $A,B$. Put $h=p-q$. On the old vector the move using $A,B,2q$ leaves degree $h$, entries $A-2q,B-2q$, and tail $2W(q,h)$. The new vector has degree $7p-q$, entries $A+k,B+k,(2p)^5,2h$, and the same tail; an exponent counts repeated entries. Apply the following moves, ignoring zero entries. Labels refer to the current sizes.
\[
\begin{array}{c|c}
\text{three chosen entries}&\text{added defect}\\\hline
 A+k,\ B+k,\ 2p&-2p\\
 2p,\ 2p,\ 2p&-(p+q)\\
 2p,\ 2h,\ B+h&-(B+h)\\
 A+h,\ h,\ h&-h\\
 h,\ A,\ A&-A
\end{array}
\]
The result is precisely the old reduced vector just described, up to zeros and permutation.

For $R$ write $r=p-6q>0$. Its transformed pair is $(6r+q,r)$, still coprime, and $H$ is unchanged. The old source weights decompose as $(2q)^6,2W(q,r)$, even when the common tail starts with additional entries of size $2q$. The new target sides equal $A+3(r-q), B+3(r-q)$. In the product basis the pairing is
\[
 (A,B;m)\cdot (a,b;n)=Ab+Ba-m\cdot n.
\]
On the six designated entries use the three roots $(1,1;\mathbf1_I)$ with
$I=1234,1256,3456$. Their squares are $-2$ and their pairwise products vanish. Reflection in each is a Cremona action: split the four indices into disjoint pairs and write its root as $U+V$ with $U=(1,0;\mathbf1_{I_1})$, $V=(0,1;\mathbf1_{I_2})$. These are standard triple-move roots in the stabilized projective-plane basis, and $U\cdot V=1$, so the reflection in $U+V$ is conjugate to that in $V$ by the reflection in $U$. Each of the three orthogonal roots pairs to $A+B-8q=r-q$ with the old vector. Their commuting reflections add $3(r-q)$ to each product degree and $2(r-q)$ to each of the six weights. The common tail is untouched. This yields exactly the packing vector for $R(z)$.
\end{proof}
If $3+2\sqrt2<z<6$, apply $S^{-1}$, which sends $(p,q)$ to $(q,6q-p)$. The new denominator is positive and strictly smaller than $q$, and $S^{-1}(z)>z$. Repetition must reach $z\ge6$. If $6<z<7$ then $R(z)>7$. Consequently it suffices to test $z=6$ and the whole range $z\ge7$. At $z=6$ the vector in projective-plane coordinates reduces as follows:
\[
 (7;4,3,2^6)\ \longmapsto\ (5;2^6,1)\ \longmapsto\ (4;2^3,1^4)
 \ \longmapsto\ (2;1^4)\ \longmapsto\ (1;1),
\]
with zeros deleted. The last vector is in the closed packing cone, so the entire $S$-orbit of $6$ fills. Here $H=1$, giving the two consecutive side lengths of Theorem~\ref{th:main}. No $z\in(6,7)$ maps to $6$ under $R$.

\subsection{ECH inequalities on the fundamental range}
For a wall take integers $P,Q,t>0$ with $P/Q\ge7$ and
\[
 t^2=H(P,Q)+8,\qquad d=(P+Q+t)/4,\qquad e=(P+Q-t)/4
\]
nonnegative integers, with $P,Q$ odd. Then $2de=PQ-1$ and $2(d+e)=P+Q$.
At zero-based ECH index $k=(d+1)(e+1)-1=(PQ+P+Q-1)/2$, the capacity of $E(1,P/Q)$ is exactly $P$. In fact the count strictly below the line $Qi+Pj=PQ$ is $(PQ+P+Q-g)/2$ by Pick's theorem, with $g=\gcd(P,Q)$, and exactly $g+1$ pairs lie on it. The same index for $P(A,B)$ has capacity at most $Ae+Bd$ by the rectangle pair $(e,d)$; both ECH formulas are due to Hutchings \cite[Proposition~1.2 and Theorem~1.4]{hutchquant}. Monotonicity below and above $P/Q$, using source scaling on the lower side, gives
\[
               c_{A,B}(z)\ \ge\ \frac{\min(P,Qz)}{Ae+Bd}.
\]
At the candidate $z=p/q$ this excludes volume precisely when the displayed lower bound exceeds $1/(2q)$.

Write $v=(p,q)$, $c=(P,Q)$, and let
\[
 B_H(v,c)=pP-3(pQ+qP)+qQ,\qquad \delta=|pQ-qP|,\qquad
 \lambda_t=(t+\sqrt{t^2-4})/2.
\]
For ratios $p/q,P/Q\ge7$ we have $B_H(v,c)>0$ and $H(c)>0$. The wall inequality $2\min(qP,pQ)>Ae+Bd$ is equivalent to
\[
                  t\sqrt{H(v)}>B_H(v,c)+4\delta.
\]
It holds strictly at $p/q=P/Q$. If $\delta>0$, the identity
$B_H(v,c)^2-8\delta^2=H(v)(t^2-8)$ shows that the inequality is equivalent to
\begin{equation}
                  B_H(v,c)/\delta>t\lambda_t-4.             \label{eq:wall}
\end{equation}
Indeed, writing $b=B_H(v,c)/\delta$, squaring reduces this to
$b^2-(t^2-8)b-3t^2+16>0$; its positive root is $t\lambda_t-4$.
For fixed $c$, the ratio on the left of \eqref{eq:wall} decreases strictly as $z$ moves away from $P/Q$ on either side. This follows by differentiating $((P-3Q)z+Q-3P)/|Qz-P|$; the magnitude of the numerator of the derivative is $H(P,Q)>0$.

\subsection{The odd mutation tree covers every rational candidate above seven}
Fix an odd $n\ge7$. The following arithmetic tree is the odd case of \cite[Section~2.2, Theorem~3.1.3]{mpw}. Its root consists of the three ordered triples of individual coordinates $(P,Q,t)$
\[
 L=(n,1,n-3),\quad M=(n^2-n-1,n-2,n^2-4n+1),\quad R=(n+2,1,n-1).
\]
Write $t_L$ for the third entry of $L$ and likewise for other entries, and call $P/Q$ the center of an entry. The two children of a tree node are
\[
 x(L,M,R)=(L,t_L M-R,M),\qquad y(L,M,R)=(M,t_R M-L,R).
\]
All three coordinates are combined linearly. We give the arithmetic verification (cf. \cite[Section~2.2, conditions (a)--(d) and Remark~2.2.1]{mpw}). For two entries let $[C,C']=Q_C P_{C'}-P_C Q_{C'}$, and define $G(C,C')=t_Ct_{C'}-B_H(C,C')$, using the first two coordinates in $B_H$. The seed satisfies $G(C,C)=8$ on each entry and $G(C,C')=4[C,C']$ on ordered pairs. Direct substitution gives
\[
 [L,M]=t_R,\qquad [M,R]=t_L,\qquad [L,R]=t_Lt_R-t_M.
\]
These identities persist. For $X=t_LM-R$ we have $G(X,X)=8t_L^2-8t_L[M,R]+8=8$, $[L,X]=t_M$, $[X,M]=t_L$ and $[L,M]=t_L t_M-t_X$. Bilinearity gives $G(L,X)=4[L,X]$ and $G(X,M)=8t_L-4[M,R]=4[X,M]$. The $y$ calculation reverses the endpoint roles. Initially $t_M>\max(t_L,t_R)\ge4$ and $Q_M>\max(Q_L,Q_R)>0$. Each mutation preserves these strict comparisons for its new middle entry. The positive determinant formulas thus give strict ordering of every node and of each new middle between its endpoints. All $t$ are even and $P,Q$ are odd. The values $d,e$ are integers at the root (the middle pair is $((n^2-2n-1)/2,n-1)$), and the mutations preserve their integrality by linearity. Positivity follows from $P,Q>0$ and $(P+Q)^2-t^2=8(PQ-1)$. Thus every entry gives the ECH wall just proved.

Now fix a rational $z=p/q\in[n,n+2]$. If it equals any center encountered, the corresponding strict wall excludes it. Otherwise choose $x$ or $y$ according as it lies left or right of the current middle center. This gives nested intervals containing $z$. Put $h(C)=pQ_C-qP_C$. The left endpoint has $h>0$ and the right endpoint has $h<0$.

Suppose a run of $x$ moves eventually switches to $y$. Write $s_{-1}=-h(R)>0$ for the initial right endpoint and $s_0=-h(M)>0$ for its first replacement. As long as the left endpoint stays fixed, successive middle entries have negated $h$-values $s_{j+1}=t_L s_j-s_{j-1}$. At the switch this sequence becomes negative. Consequently every positive replacement is strictly smaller than its predecessor: if $s_j\ge s_{j-1}>0$, the recurrence with $t_L\ge4$ forces all future values to be positive and strictly increasing. Every completed $x$ run strictly decreases the positive integer $-h$ of the right endpoint. A $y$ run leaves that endpoint fixed. Infinitely many switches are therefore impossible.

For an eventually constant choice, discard a finite initial segment and call the fixed endpoint $c$ with third entry $t$. The moving middle vectors $v_j=(P_j,Q_j)$ and their third entries $t_j$ obey $v_{j+1}=t v_j-v_{j-1}$ and $t_{j+1}=t t_j-t_{j-1}$. The initial $v_{-1}$ is the endpoint to be dropped. Consecutive vectors are independent, and $|\det(c,v_j)|=t_{j-1}$ by the compatibility identities. The positive integer sequence $t_j$ has $t_j/t_{j-1}\to\lambda_t$ by the recurrence (the other root is $1/\lambda_t<1$). The centers tend to
\[
 \zeta=\frac{\lambda_t P_0-P_{-1}}{\lambda_t Q_0-Q_{-1}},
\]
which is irrational since the consecutive vectors are independent and $\lambda_t$ is quadratic irrational. With $\delta_j=|\det(c,v_j)|$ we have
\[
 \frac{\sqrt{H(v_j)}}{\delta_j}
 \ =\frac{\sqrt{t_j^2-8}}{t_{j-1}}\longrightarrow\lambda_t,\qquad
 \frac{B_H(v_j,c)}{\delta_j}\longrightarrow
 \sqrt{8+(t^2-8)\lambda_t^2}=t\lambda_t-4.
\]
The last equality uses $\lambda_t^2-t\lambda_t+1=0$. Therefore \eqref{eq:wall} holds throughout the interval strictly between the fixed endpoint and $\zeta$, by strict monotonicity. These are the only points of the limiting interval apart from its endpoints. The fixed center is blocked, and $z$ cannot equal the irrational endpoint $\zeta$. This proves strict obstruction for every rational center in $[n,n+2]$, including $[7,9]$. The union of these intervals over all odd $n\ge7$ is $[7,\infty)$. Lemma~\ref{lem:sym} now completes the proof of Theorem~\ref{th:main}.

\section{Ellipsoids in sphere bundles over positive-genus surfaces}\label{sec:ruled}

Write
$E(u,v)=\{\pi|z_1|^2/u+\pi|z_2|^2/v\le1\}$ with the standard
symplectic form, and let $B(u)=E(u,u)$. Define
\[
 c_{M,\omega}(a)=\inf\{\lambda>0:
   E(1,a)\text{ symplectically embeds in }(M,\lambda\omega)\},
 \qquad a\ge1.
\]
One obtains the same infimum using open ellipsoids, by restriction and
small rescaling.

\begin{theorem}\label{thm:formula}
Let $(M,\omega)$ be a closed symplectic ruled four-manifold over
a surface of genus $g\ge1$, or any finite symplectic blowup thereof.
Choose a ruled blowup marking, let $F$ be its fiber class, and set
$f=\int_F\omega$ and $V=\int_M\omega\wedge\omega$. Then
\[
             c_{M,\omega}(a)=\max\left\{\frac1f,\sqrt{\frac aV}\right\}
             \quad(a\ge1).
\]
In particular this function has at most one corner. Both topological
bundle types and arbitrary real symplectic areas are allowed.
\end{theorem}

Cristofaro-Gardiner, Holm, Mandini and Pires \cite[\S1.3]{cg}
proposed the absence of staircases here and identified the reduction
from ellipsoids to ball packings as the step to supply. Biran computed
packing obstructions for products, and Holm--Kessler gave the general
positive-genus blowup cone and Gromov width
\cite[Corollary~5.C]{biran}, \cite[Lemma~4.8, Remarks~4.9--4.10]{hk}.
We use the local ellipsoid surgery of McDuff together with the
relative cone theorem to carry out the reduction for a fixed target
form.

\paragraph{Ruled forms and markings.}
In a ruled blowup marking write $E_1,\ldots,E_k$ for the old
exceptional classes, taken as total transforms when needed. A
blowup form has disjoint embedded symplectic spheres in the classes
$F,E_1,\ldots,E_k$ \cite[Definition~2.7]{hk}. We use such a marking
for the given ruled symplectic manifold. The fiber class is intrinsic
by \cite[Lemma~4.7]{hk}. This permits blowups at
infinitely near points as well: in the natural total-transform basis
the first Chern class is the standard blowup class, and a form with
that Chern class is a blowup form \cite[proof of Lemma~4.8]{hk}.
Actual areas here equal $2\pi$ times the encoding coordinates used
in \cite{hk}.

For a blowup form the complete list of exceptional sphere classes is
$E_i,F-E_i$ \cite[(2.12)]{hk}. After $r$ more blowups with
total-transform classes $G_1,\ldots,G_r$ the same list gains precisely
$G_j,F-G_j$. In this marking
\[
   \alpha=\pi^*[\omega]-\sum_{j=1}^r u_j\PD(G_j),
   \qquad \pi:\widehat M\to M,
\]
belongs to the symplectic cone component of a small standard blowup if
$0<u_j<f$ and $\sum u_j^2<V$. Indeed its fiber and old evaluations
are unchanged, its new exceptional evaluations are $u_j$ and $f-u_j$,
and its square is $V-\sum u_j^2$. This is the ruled cone description
in \cite[Lemma~4.8]{hk} and \cite[discussion preceding
Proposition~1.2.15]{mo}. One may also interpolate from small weights
to the $u_j$ within the same positive cone.

Two cohomologous blowup forms in this marking are symplectomorphic.
In detail, \cite[Lemma~2.11]{hk} gives a homology-trivial
diffeomorphism after which they are deformation equivalent. The
deformation-to-isotopy theorem for ruled blowups
\cite[Theorem~1.2.12 and Corollary~1.2.13 with empty singular set]{mo}
gives a symplectomorphism. This will identify our output with the
specified target, including its preexisting blowups.

\begin{lemma}\label{lem:strict}
If $0<u\le v$, $u<f$, and $uv<V$, then $E(u,v)$ embeds
symplectically in $(M,\omega)$.
\end{lemma}
\begin{proof}
For $u=v$ this is the ball-packing criterion
\cite[Remark~4.9]{hk}. First take $v/u>1$ rational. Subtractive Euclid
on $(u,v)$ produces the finite weights $w_1,\ldots,w_r$ with
$\max_j w_j=u$ and $\sum_j w_j^2=uv$: each subtraction removes a
square of the corresponding size. McDuff's outer approximation
\cite[\S3.1, Lemma~3.8, and \S3.2, Claim~1]{mcduff} gives a local
toric resolution of a neighborhood of $E(u,v)$. Its blowup sizes
$u_1,\ldots,u_r$ can be chosen arbitrarily close to the $w_j$.
The resulting compact divisor $S$ is a chain of symplectic spheres
with orthogonal intersections. Its components are the proper
transforms of the local exceptional spheres, hence their classes
belong to the span of the $G_j$. A copy of this chain having the
specified component areas, self-intersections and intersections can
be replaced locally by a neighborhood containing $E(u,v)$. This
last assertion is the symplectic neighborhood and reverse-blowup
construction in \cite[\S3.2, Claim~1]{mcduff}; see also the explicit
local description in \cite[\S3.1]{bho}. The toric approximation uses
positive component areas. Choosing an admissible perturbation small
enough also ensures
\[
                    0<u_j<f,\qquad \sum_j u_j^2<V.
\]

Fix this local model and choose $0<\rho\ll1$. In a Darboux ball
disjoint from chosen symplectic representatives of the old fiber and
old exceptional divisors, insert the local resolution scaled by
$\rho$ in area units. This gives a reference blowup
$(\widehat M,\widehat\omega_{\rho})$, and its new exceptional
evaluations are $\rho u_j$. On the same smooth manifold consider the
class $\alpha=\pi^*[\omega]-\sum_j u_j\PD(G_j)$. As observed above,
$\alpha$ is in the ordinary cone component of the reference form.
Use as relative divisor the union of $S$, the old exceptional
spheres, and the chosen old fiber. On each old sphere $\alpha$ has
the original positive area, while on every component of $S$ its
evaluation is $1/\rho$ times the reference area, since the component
class is supported in the new exceptional summand. It therefore has
the precise full-size area required by the local model.

By the relative cone theorem for blowups of rational or ruled
four-manifolds \cite[Proposition~1.2.15(i)]{mo}, there is a symplectic
form $\widehat\omega$ in class $\alpha$ preserving all these surfaces
as symplectic surfaces. The intersections in the chain may be made
orthogonal by a local isotopy \cite[Remark~1.2.2(ii)]{mo}. Reverse
the local resolution with this full-size chain. One obtains a copy of
$E(u,v)$ in a ruled blowdown $(M,\omega')$. The blowdowns undo the
ordered new blowups in the same marking. On cohomology their effect
is to discard the $G_j$ summands, so $[\omega']=[\omega]$.
The old fiber and old exceptional spheres were disjoint from this
surgery and remain symplectic. Consequently $\omega'$ is a blowup
form in the original marking, and the cohomologous-form uniqueness
above gives $(M,\omega')\cong(M,\omega)$ symplectically.

For arbitrary $v/u>1$ choose $v'>v$ with $v'/u$ rational and
$uv'<V$. The embedding of $E(u,v')$ contains the desired ellipsoid.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
The volume of $E(1,a)$ is $a/2$, so an embedding into $(M,\lambda\omega)$
requires $a\le\lambda^2 V$. The ellipsoid contains balls of every
capacity below one. The fiber bound for the Gromov width of the target
\cite[Remark~4.9]{hk} therefore requires $1\le\lambda f$.
Conversely, any $\lambda$ strictly larger than the displayed maximum
satisfies $1<\lambda f$ and $a<\lambda^2 V$. Apply
Lemma~\ref{lem:strict} to $(M,\lambda\omega)$ and take the infimum.
\end{proof}

\section{Integer dilations and the choice of scale}\label{sec:scales}
For positive $u,v$ write $P=u+v$, $\beta=1/u+1/v$, $\theta=v/u>1$, and
\[
 L(T)=\#\{(i,j)\in\Z_{\ge0}^2:ui+vj\le T\},\qquad
 d(T)=L(T)-\frac{T^2+PT}{2uv}.
\]
Cristofaro-Gardiner, Li and Stanley \cite[Theorem~1]{cgls} classified irrational-slope triangles whose integer-dilate count is a quasipolynomial. In this notation their condition is that both $\beta$ and $P\beta$ are integers. Hardy and Littlewood \cite{hl} studied the error when $T$ varies continuously. Restricting $T$ to integers makes the scale of the triangle matter.

\begin{sourceconj}[Cristofaro-Gardiner, Holm, Mandini and Pires, {\cite[Conjecture~6.14]{cg}}]
Suppose $\theta$ is quadratic irrational and $\theta+1/\theta\in\Q$. If the quasipolynomiality condition above fails, then on integer arguments $d(T)$ is $O(\log(2+T))$ and has positive and negative excursions of order $\log T$.
\end{sourceconj}
The displayed conjecture in \cite{cg} imposes the two hypotheses on the ratio. In the surrounding geometric application the authors have also normalized $P$ to be an integer. The distinction changes the answer. We prove the assertion whenever $P$ is rational and give a counterexample to the formulation allowing arbitrary scales. The example has irrational $P$ and hence does not arise in the normalization of the staircase argument.

\begin{theorem}[Rational perimeter]\label{th:ratper}
Suppose $\theta$ is irrational, $\theta+\theta^{-1}\in\Q$ and $P\in\Q$. If $\beta,P\beta$ are integers then $d(T)$ is periodic on the nonnegative integers. Otherwise $d(T)$ has excursions of each sign of order $\log T$ there, and $d(T)=O(\log(2+T))$.
\end{theorem}
\begin{proof}
First let $P$ be an integer. The reciprocal axes $x=1/u$, $y=1/v$ are quadratic conjugates since $x+y=\beta=(\theta+\theta^{-1}+2)/P$ and $xy=\beta/P$ are rational. The layer count in the proof of Lemma~\ref{lem:perimeter-divisibility} and \eqref{eq:all-perimeter-residues} hold for these axes. When $\beta\notin\Z$, Theorem~\ref{thm:arithmetic} gives logarithmic excursions of both signs for the sum of the $P$ residue errors. At least one of its $P$ summands has that sign and at least the average magnitude. For each residue the rotation increments are $Px=1+\theta$ and $Py=1+1/\theta$. They have bounded partial quotients. Denjoy--Koksma on the convergent blocks of the Ostrowski expansion gives the logarithmic upper bound. For integral $\beta$, $g(k)=\{kx\}+\{ky\}-1=0$ for $k>0$, giving periodicity.

Now let $P=A/B$ in lowest terms and replace $u,v$ by $Bu,Bv$. For the resulting error, $d'(BT)=d(T)$. Along each fixed residue modulo $A$, two consecutive values of $d'(An+r)$ differ by at most one by the layer formula. Since $A,B$ are coprime, a sampled argument divisible by $B$ occurs within $B$ such steps. Both signs and the logarithmic order therefore persist on the sampled arguments. The periodic case restricts to a periodic sequence. For the scaled axes the reciprocal sum is $\beta/B$, an integer exactly when both $\beta$ and $P\beta$ are integers.
\end{proof}

\medskip
\noindent\textbf{A bounded, nonperiodic family.}
For each integer $k\ge3$, set
\[
 \theta=\frac{k+\sqrt{k^2-4}}2,\qquad
 u=\frac1{\theta-1},\qquad v=\frac{\theta}{\theta-1},
 \qquad x=\theta-1 .
\]
For every nonnegative integer $t$,
\[
 L(t)=1+(k-2)\binom{t}{2}+\lfloor tx\rfloor,\qquad
 d(t)=1-\{tx\}.
\]
In particular $d(t)$ is bounded and has dense range in $[0,1]$ in the
sense that its set of values has closure $[0,1]$.

\begin{proof}
We have $\theta+\theta^{-1}=k$ and $v-u=1$.
Translation by the second coordinate vector gives
\[
 L(t+v)-L(t)=1+\left\lfloor (t+v)/u\right\rfloor.
\]
Indeed, translation accounts for exactly the lattice points with positive
second coordinate, leaving the points on the horizontal axis.
Translation by the first coordinate vector, this time starting at $t+1$,
likewise gives
\[
 L(t+v)-L(t+1)=1+\left\lfloor (t+v)/v\right\rfloor .
\]
Since $1/u=x$, $v/u=x+1$ and $1/v=x-(k-2)$, subtraction at integral
$t\ge0$ yields
\[
 L(t+1)-L(t)
 =(k-2)t+\lfloor(t+1)x\rfloor-\lfloor tx\rfloor .
\]
Summation and $L(0)=1$ prove the first formula. For the second, use
$1/(uv)=k-2$ and $\beta=2x-(k-2)=\sqrt{k^2-4}$.  Irrationality of
$x$ implies density of its fractional parts.
\end{proof}

Here $P\beta=k+2$ is integral, $\beta=\sqrt{k^2-4}$ is irrational, and $P=\sqrt{k^2-4}/(k-2)$ is irrational. In the smallest example $u=\varphi^{-1}$ and $v=\varphi$. It is useful to compare this with the distinct triangle in \cite[Example~1]{cgls}, whose integer count is a polynomial.

\subsection*{All bounded cases in the quadratic field}
Assume $\tau=\theta+\theta^{-1}\in\Q$ and let $K=\Q(\theta)$. Put $D_\pm=v\pm u$ and $\gamma_\pm=1/u\pm1/v$.

\medskip\noindent\begin{theorem}[Axes in the quadratic field] If $u,v\in K$, then $(d(t))_{t\ge1}$ on the integers is bounded if and only if at least one of the following conditions holds.
\[
 \gamma_+,\,D_+\gamma_+\in\mathbb Z,
 \qquad\text{or}\qquad
 \gamma_-,\,D_-\gamma_-\in\mathbb Z .
\]
\end{theorem} The first condition is the quasipolynomiality condition of Cristofaro-Gardiner, Li and Stanley \cite{cgls}. Both products $D_\pm\gamma_\pm=\tau\pm2$ are rational. In particular, either displayed condition forces $D_\pm$ to be rational for its corresponding sign.

\begin{proof}
Let $C_t(j)=\sum_{i=1}^j(\{it\}-1/2)$ for nonnegative integers $j$, and extend it to all integers by the difference equation $C_t(j)-C_t(j-1)=\{jt\}-1/2$. For $j>0$ and irrational $t$ one has $C_t(-j)=C_t(j-1)+1/2$. For any integers $m,n$ with $mu+nv\ge0$, translations along the two coordinate axes give
\[
 d(mu+nv)=1-C_\theta(n)-C_{1/\theta}(m).
\]
Indeed the successive changes in $d$ on increasing $n$ and $m$ are $1/2-\{(n+1)\theta\}$ and $1/2-\{(m+1)/\theta\}$, respectively. A lattice path from $(0,0)$ to $(m,n)$ can be taken in the allowed half-plane by doing the positive steps first.

As $u,v$ form a rational basis for $K$, there are integers $m,n$ and $D>0$ with $mu+nv=D\in\mathbb Z$. Put $a=|n|$, $b=|m|$. If the error is bounded, the preceding identity and the negative-index convention show that $C_\theta(aj)+C_{1/\theta}(bj)$ is bounded for all $j\ge0$.
We show that this forces $a=b$. For $a\ne b$ let $q$ be the reduced denominator of $\tau$, set $R x=x+q\theta\bmod1$ and $w(z)=\{z\}-1/2$. On grouping in blocks of $q$, the sums become Birkhoff sums starting at $0$ of
\[
 g(x)=\sum_{i=1}^{qa}w(ax+i\theta)+
      \sum_{i=1}^{qb}w(-bx+i/\theta).
\]
An empty sum here has value zero. On every continuity interval $g$ is affine of nonzero slope $c=q(a^2-b^2)$. If its sums at $0$ were bounded by $B$, then every sum $g_N=\sum_{j=0}^{N-1}g\circ R^j$ would be bounded by $2B$ on the dense orbit of $0$, hence almost everywhere by piecewise continuity. The Ces\`aro transfer argument gives an $L^1$ function $h$ with $g=h-h\circ R$: indeed the Ces\`aro averages of $g_N$ are bounded in $L^2$ and any weak limit satisfies the claimed equation because $g$ has zero spatial mean. In particular $\|g_N\|_1\to0$ along convergent denominators of $q\theta$.
But $g_N$ is affine with slope $Nc$ on at most $C N$ pieces. The integral of the absolute value of an affine function of slope $s$ on an interval of length $\ell$ is at least $|s|\ell^2/4$. Summing and using Cauchy--Schwarz gives $\|g_N\|_1\ge |c|/(4C)$, a contradiction.

Consequently $a=b$, which forces either $D_+\in\mathbb Q$ or $D_-\in\mathbb Q$. The rational-perimeter case is covered by Theorem~\ref{th:ratper}. For completeness, consider the other case, $D_-=A/B$ with positive coprime integers $A,B$. Replace $u,v$ by $Bu,Bv$. This changes the error at integer $t$ into the error for the new axes at $Bt$. For the new axes the difference is $A$. The identity along the lattice direction $(-1,1)$ shows on the subsequence $t'=A B j$ that boundedness forces boundedness of $C_\theta(Bj)+C_{1/\theta}(Bj)$. The single-step changes are bounded, so this sum is bounded at every positive integer. Duke's theorem \cite{duke} forces $\tau\in\mathbb Z$.

Until the end of this paragraph use the scaled axes and let $\gamma=1/u-1/v$ for those axes. For $0\le r<A$, subtracting the two expressions for $L(t+v)$ obtained by translating from $t$ and from $t+A$ gives
\[
 d(A(N+1)+r)-d(AN+r)
 =\{N\theta+r/v\}-\{N\theta+r/u+\theta\}.
\]
Here $A/u=\theta-1$ and $A/v=1-1/\theta$, which agree modulo $1$ under our assumption on $\tau$. Each increment has magnitude at most $1$. The integers $AN+r$ divisible by $B$ correspond to one residue of $N$ modulo $B$, so boundedness on the sampled progression is equivalent to boundedness for all $N$ on that residue $r$. Up to sign, the displayed difference is the translate of a centered indicator of an interval of length $\{\theta+r\gamma\}$. By the Hecke--Ostrowski--Kesten theorem \cite[Theorem 5]{kesten} its sums are bounded if and only if $\theta+r\gamma\in\mathbb Z+\theta\mathbb Z$. Since $\gamma=(\tau-2)/A$ is rational, this holds exactly when $r\gamma\in\mathbb Z$. For $A>1$ choose $r=1$. For $A=1$, $\gamma=\tau-2$ is already an integer. Conversely, integral $\gamma$ implies boundedness at every residue by the same criterion.

Returning to the original axes, the conditions obtained are $\tau-2\in\mathbb Z$ and $\gamma_-/B\in\mathbb Z$.
Since $D_-=A/B$ in lowest terms and $D_-\gamma_-=\tau-2$, these are equivalent to $\gamma_-,D_-\gamma_-\in\mathbb Z$. This proves both directions.
\end{proof}

\section{Triangle counts at almost every scale}\label{sec:metric}

Fix an irrational number $\theta>1$. For $t\ge0$ put
\[
 L(t)=\#\{(i,j)\in\Z_{\ge0}^2:i+\theta j\le t\},
 \qquad
 d(t)=L(t)-\frac{t^2}{2\theta}-\frac{1+\theta^{-1}}2t .
\]
The error for integer dilates of the triangle with defining coefficients
$u=1/\lambda$, $v=\theta/\lambda$ is $d(n\lambda)$. The condition
$\theta>1$ fixes an ordering of the two axes.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ with the following property. Fix
$0<\delta<1/6$. For Lebesgue-almost every $\lambda>0$, for both signs
$\sigma\in\{-1,1\}$, and for every sufficiently large dyadic integer
$N=2^j$,
\[
 \#\{N\le n<2N:\ \sigma d(n\lambda)> c\delta\log N\}
 \gg_{\theta,\lambda,\delta} N^{1-\delta}.
\]
If $\theta$ has bounded partial quotients, $d(t)=O_\theta(\log(2+t))$
for all real $t\ge0$.
\end{theorem}

Hardy and Littlewood studied the real-parameter count and obtained its
logarithmic upper bound for bounded partial quotients \cite{hl}.
In their work on symplectic staircases, Cristofaro-Gardiner, Holm,
Mandini and Pires asked for logarithmic excursions at integer dilations
for triangles satisfying the hypotheses of Conjecture~6.14 as stated in Appendix~\ref{sec:scales} \cite[Conjecture 6.14]{cg}.
Theorem~\ref{thm:main} gives those excursions for almost every choice
of scale at each such slope, with a quantitative frequency bound.
The assignment of scale remains important for applying the question
to an individual symplectic domain.

\begin{corollary}\label{cor:dim}
The set of scales $\lambda>0$ satisfying either of the conditions
\[\limsup_{n\to\infty} \frac{d(n\lambda)}{\log n}\le0,\qquad
\liminf_{n\to\infty}\frac{d(n\lambda)}{\log n}\ge0\]
has Hausdorff dimension at most $5/6$.
\end{corollary}

\subsection{A positive measure of excursions at real dilates}
Let $w(x)=\{x\}-1/2$ on $\T=\R/\Z$, and set
$S_h(x)=\sum_{r=0}^{h-1}w(x+r\theta)$ for $h\ge1$.
Writing $t=\theta(M+z)$, $M\in\Z_{\ge0}$, $0\le z<1$, and summing
horizontal rows gives
\begin{equation}\label{eq:rows}
 d(t)=\frac{1+(\theta-1)z-\theta z^2}{2}-S_{M+1}(\theta z).
\end{equation}
Indeed, $L(t)=\sum_{r=0}^M(1+\lfloor\theta(r+z)\rfloor)$.
The first term on the right of \eqref{eq:rows} is uniformly bounded.

\begin{lemma}\label{lem:real}
There is an absolute $b>0$ such that, for fixed $\delta\in(0,1)$
and any compact scale interval $K=[a,A]\subset(0,\infty)$,
\[
 \meas\{t\in[5\lambda N/4,7\lambda N/4]:
                 \sigma d(t)\ge b\delta\log N\}
 \gg_{K,\theta}N^{1-\delta}
\]
for $N$ sufficiently large, uniformly in $\lambda\in K$ and
$\sigma\in\{-1,1\}$.
\end{lemma}

\begin{proof}
Set $H=\lfloor N^\delta\rfloor$. Apply Schmidt's Theorem~1
\cite{schmidt} to the sequence $0,\{\theta\},\{2\theta\},\ldots$.
For some $1\le m\le H$ and some $y\in[0,1]$ the discrepancy of the
first $m$ points in $[0,y)$ exceeds $c_0\log H$ in absolute value, with
an absolute $c_0>0$. This discrepancy, with its sign, is
$S_m(-y)-S_m(0)$.
It follows that $|S_m(x_0)|\ge c_0\log H/2$ at some $x_0$.
For $s\ge0$ one has $S_m(x+s)\le S_m(x)+ms$. Thus, throughout
an interval $J$ of length $1/(2m)$, one has
$|S_m(x)|\ge c_0\log H/2-1$. Use the interval to the left of $x_0$
at a positive value and to the right at a negative value.

Put $B=c_0\log H/8$. For all sufficiently large $N$ the preceding bound
is greater than $2B$. The identity
\[
 S_{h+m}(x)-S_h(x+m\theta)=S_m(x)
\]
implies
\[
 \meas\{|S_{h+m}|>B\}+\meas\{|S_h|>B\}\ge |J|\ge1/(2H)
\]
for every $h\ge1$, using normalized measure on $\T$.
Reflection $x\mapsto -x-(h-1)\theta$ negates $S_h(x)$ off a finite
set, so each sign has half the measure of the absolute-value event.
Let $\mathcal H$ be the consecutive positive integers $h$ such that
$[\theta(h-1),\theta h]\subset[5\lambda N/4,7\lambda N/4]$.
Since $m=o(N)$, at least $c_{K,\theta}N$ indices $h$ satisfy
$h,h+m\in\mathcal H$. Summing the measure bounds over these indices
counts each row at most twice. Consequently
\[
 \sum_{h\in\mathcal H}\meas\{x:\sigma S_h(x)>B\}
 \gg_{K,\theta}N/H.
\]
For each $h$ keep the subinterval $0\le z<1/\theta$ of row $M=h-1$
in \eqref{eq:rows}. There $x=\theta z$ runs once through $[0,1)$
and $dt=dx$. Using the opposite sign for $S_h$ in \eqref{eq:rows}
and absorbing the bounded quadratic term proves the assertion,
for example with $b=c_0/32$.
\end{proof}

\subsection{Sampling at integer multiples}
For functions on the real line define
\[
 D_N f(y)=\frac1N\sum_{N\le n<2N}f(y+\log(n/N)),\qquad
 A f(y)=\int_1^2 f(y+\log x)\,dx .
\]
A Fourier multiplier estimate allows these two operators to be compared
even for functions whose features have width $N^{-2}$.

\begin{lemma}\label{lem:sample}
Fix $\psi\in C_c^\infty(\R)$, and set
$\psi_N(y)=N^2\psi(N^2y)$. For integer $N\ge2$ and $f\in L^2(\R)$,
\[
 \|(D_N-A)(f*\psi_N)\|_2\ll_{\psi}N^{-1/6}\|f\|_2.
\]
\end{lemma}

\begin{proof}
Up to the sign of the frequency the multiplier of $D_N-A$ is
\[
 V_N(\xi)=N^{-1}\sum_{N\le n<2N}(n/N)^{i\xi}
             -\int_1^2 x^{i\xi}\,dx .
\]
We prove the weighted estimate
\[
 |V_N(\xi)|\ll N^{-1/6}(1+|\xi|/N^2)^{1/4}.
\]
For $|\xi|\le N^{1/2}$ a Riemann sum estimate gives
$O((1+|\xi|)/N)$. The integral is $O(1/|\xi|)$ at larger frequencies.
For $N^{1/2}\le|\xi|\le N^{5/3}$ the van der Corput second derivative
estimate \cite[Theorem 2.2]{gk} bounds the normalized exponential sum
by $O(\sqrt{|\xi|}/N+1/\sqrt{|\xi|})=O(N^{-1/6})$.

For $|\xi|\ge N^{5/3}$ take $H=\lfloor N^{1/3}\rfloor$ and difference
the sum with shifts $1\le h\le H$. The second derivative of the
difference phase $\xi(\log(x+h)-\log x)$ has magnitude comparable to
$h|\xi|/N^3$ on the overlap. The same estimate bounds each differenced
sum, normalized by $N$, by
\[
 O\left(\sqrt{h|\xi|/N^3}+\sqrt{N/(h|\xi|)}\right)
 =O\left(N^{-1/3}(1+\sqrt{|\xi|/N^2})\right).
\]
The van der Corput differencing inequality \cite[Lemma 2.5]{gk}
bounds the square of the original normalized sum by this last bound
plus $O(H^{-1})$, giving the claimed weighted estimate.
The factor $(1+|\xi|/N^2)^{1/4}$ is absorbed by the rapid decay of
$\widehat\psi(\xi/N^2)$. Plancherel's theorem concludes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Work on $K=[a,A]\subset(0,\infty)$ and fix $\sigma=\pm1$.
Let $f_N$ be the indicator of the following subset of the log-coordinate:
\[
 \{y:\ a/2\le e^y\le3A,\quad \sigma d(Ne^y)\ge b\delta\log N\}.
\]
Take a nonnegative smooth kernel $\psi$ of integral one supported in
$[0,1]$ for $\sigma=1$ and in $[-1,0]$ for $\sigma=-1$, and write
$g_N=f_N*\psi_N$. Then $0\le g_N\le1$ and $\|f_N\|_2=O_K(1)$.

Lemma~\ref{lem:real} gives
\begin{equation}\label{eq:lower}
 A g_N(\log\lambda)\ge c_K N^{-\delta}\qquad(\lambda\in K),
\end{equation}
where $c_K>0$ may also depend on $\theta$. Indeed for every
$|s|\le N^{-2}$ the interval of $t=N\lambda e^{-s}x$, $1\le x\le2$,
contains $[5\lambda N/4,7\lambda N/4]$ for all large $N$.
Throughout this latter interval the cutoff $a/2\le t/N\le3A$ holds,
and $dx=e^s dt/(N\lambda)$.

There is a constant $C_{K,\theta}$ such that whenever $e^y\in[a,2A]$,
\begin{equation}\label{eq:stable}
 g_N(y)>0\quad\Longrightarrow\quad
 \sigma d(Ne^y)\ge b\delta\log N-C_{K,\theta}.
\end{equation}
In fact there is $s$ in the support of $\psi_N$ with
$\sigma d(Ne^{y-s})\ge b\delta\log N$. The two arguments differ by
$O_K(1/N)$. The subtracted polynomial changes by $O_{K,\theta}(1)$,
and monotonicity of $L$ gives the required direction for each sign.

By Lemma~\ref{lem:sample}, \eqref{eq:lower} and Chebyshev's inequality,
the set of $\lambda\in K$ on which
$D_Ng_N(\log\lambda)<c_K N^{-\delta}/2$ has Lebesgue measure
\begin{equation}\label{eq:measure}
 O_{K,\theta,\psi}(N^{-1/3+2\delta}).
\end{equation}
Passing between $d\log\lambda$ and $d\lambda$ only changes constants on
$K$. Outside the exceptional set at least $(c_K/2)N^{1-\delta}$
summands in $D_Ng_N$ are positive. Apply \eqref{eq:stable} there.
The bound in \eqref{eq:measure} is summable over dyadic $N$ whenever
$\delta<1/6$. Borel--Cantelli, the two signs and a countable exhaustion
by compact $K$ give the first assertion with $c=b/2$.

For the upper assertion, Denjoy--Koksma bounds $|S_q(x)|$ by the
total variation of $w$ for each convergent denominator $q$ of $\theta$,
uniformly in $x$. An Ostrowski expansion partitions any orbit segment of
length $h$ into $O_\theta(\log(2+h))$ such blocks if the partial
quotients are bounded. Apply \eqref{eq:rows}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dim}]
Fix $K$, and work on a larger compact interval $K'$ containing it in its
interior. Fix $0<\delta<1/6$ and one sign $\sigma$. For dyadic $N$ let
\[
 F_N=\{\lambda\in K: \max_{N\le n<2N}\sigma d(n\lambda)
                              \le b\delta\log N/4\}.
\]
At each point of $F_N$ attach an interval of length $N^{-2}$ to its
left if $\sigma=1$ and to its right if $\sigma=-1$. At every $\lambda'$
in this interval, monotonicity of $L$ and the derivative bound for the
subtracted polynomial give, for every $n$ in the block,
\[
 \sigma d(n\lambda')\le b\delta\log N/4+O_{K',\theta}(1).
\]
For all large $N$, \eqref{eq:stable}, applied on $K'$, implies
$D_Ng_N(\log\lambda')=0$ throughout this interval, with $g_N$
constructed using $K'$. Thus the union of the attached intervals has
measure $O_{K',\theta,\psi}(N^{-1/3+2\delta})$ by \eqref{eq:measure}.
Take a maximal $2N^{-2}$-separated subset of $F_N$. Its attached
intervals are disjoint, so it has $O(N^{2-1/3+2\delta})$ points.
Their $2N^{-2}$-neighborhoods cover $F_N$. The sum over dyadic $N$ of
the $s$-powers of these diameters converges for $s>5/6+\delta$.
Hence $\dim_H(\limsup_N F_N)\le 5/6+\delta$.
The set with $\limsup_n\sigma d(n\lambda)/\log n\le0$ lies in this
limsup for every $\delta>0$. Let $\delta\downarrow0$, take the union
of the two signs and exhaust $(0,\infty)$.
\end{proof}

\section*{Origin of the draft and invitation to collaborators}
Jonathan Noel prompted ChatGPT (OpenAI, Astra Ultra) to select and investigate the staircase problem, pursue both rational and irrational accumulation, and prepare the results for other mathematicians to take forward. The AI proposed the arguments, checked computations, consulted the references, and prepared the text and figures. The conjectures and the known staircase constructions are those of the authors cited in Section~1. This draft awaits independent human verification.

The project is offered through Proofs and People. Readers are invited to join or coordinate a team, check and develop the proofs, and publish the resulting work under their own names. For the rational argument, the two steps most worth checking together are Lemma~\ref{lem:terminal-relation} and Theorem~\ref{thm:terminal}. For the irrational argument, start with \eqref{eq:all-perimeter-residues} and the signed-excursion proof in Section~\ref{sec:conjugates}. The sharp logarithmic rate and the appendices can be checked separately. A personal acknowledgement to Jonathan Noel is optional.

\end{document}